\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=2.5cm]{geometry}
\usepackage{xcolor,framed}
\usepackage[section]{placeins}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,fit,backgrounds,calc}
\usepackage{pgfplots}
\pgfplotsset{compat=1.17, illustration/.style={
  width=7.6cm, height=5.6cm, axis lines=left, axis line style={black!45,-}, tick style={black!45},
  grid=major, major grid style={black!10, line width=.4pt}, scaled ticks=false,
  tick label style={font=\footnotesize, /pgf/number format/fixed}, label style={font=\small}, title style={font=\small},
  legend style={draw=none, fill=none, font=\footnotesize}, legend cell align=left}}
\definecolor{seriesone}{HTML}{257DE0}
\definecolor{seriestwo}{HTML}{F47230}
\definecolor{seriesthree}{HTML}{00B894}
\tikzset{series/.style={line width=1.1pt, line join=round, line cap=round}, reference/.style={black!60, line width=.8pt, dash pattern=on 4pt off 2.7pt}}
\usepackage{hyperref}

\definecolor{linkcolor}{HTML}{0F4F9E}
\hypersetup{
  colorlinks=true, linkcolor=linkcolor, citecolor=linkcolor, urlcolor=linkcolor,
  pdfauthor={Adrien Portier},
  pdftitle={The Distribution of Individual Lifespan Limits from Population Mortality: Exact Inversion and Sharp Bounds}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}{Definition}[section]
\newtheorem{example}{Example}[section]
\theoremstyle{remark}
\newtheorem{remark}{Remark}[section]
\numberwithin{equation}{section}

\newcommand{\oointerval}[2]{\mathopen{]}#1,#2\mathclose{[}}
\newcommand{\cointerval}[2]{\mathopen{[}#1,#2\mathclose{[}}
\newcommand{\PP}{\mathrm{P}}
\newcommand{\EE}{\mathrm{E}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\defeq}{\triangleq}

\newenvironment{mainresult}
  {%
   \MakeFramed{\advance\hsize-\width\FrameRestore}}
  {\endMakeFramed}

\newcommand{\ocinterval}[2]{\mathopen{]}#1,#2\mathclose{]}}
\newcommand{\ind}[1]{\mathbf 1_{#1}}

\title{The Distribution of Individual Lifespan Limits\\ from Population Mortality: Exact Inversion and Sharp Bounds}
\author{Adrien Portier\thanks{Email: \href{mailto:portier.adrien@outlook.com}{portier.adrien@outlook.com}.}\\[2pt]\small Master's student in Actuarial Science, UCLouvain, Belgium}
\date{January 2027}

\begin{document}

\maketitle

\begin{abstract}
If the maximal attainable age differs between individuals, the upper endpoint of the population lifetime distribution is only the largest individual limit. We ask what population mortality says about the distribution of the individual limits. First, suppose that an individual with limit $\omega$ has the remaining-lifetime survival function $(1-t/\omega)_+^a$ for a fixed $a>0$. Then the population survival function $S$ and $a$ determine the distribution of the limits, and we give an explicit formula. If the population has a constant force of mortality, the limits have a gamma distribution. Hence a mortality plateau is compatible with a finite limit for every individual, and lifetimes from such a population cannot decide whether individual limits exist. The exponent $a$ cannot be estimated from lifetimes, which can only bound it from above; it has to be assumed. Second, suppose only that every individual remaining lifetime has a nonincreasing density, and let $f$ be the population density. Then the proportion of individuals whose limit exceeds $x$ is at least $S(x)+xf(x)$. One population attains this bound for all $x>0$ simultaneously. A bound of the same kind holds for $(k+1)$-monotone survival functions. Third, we let the individual force of mortality $m$ increase, with $m'\le m^2/a$. For $a\le1$, the inversion with exponent $a$ then remains a lower bound, and it is attained. For $a>1$, we give a lower bound that depends only on $S(x)$ and $f(x)$. This assumption covers the Gompertz model beyond an age that is higher for larger $a$.
\end{abstract}



\section{Introduction}\label{sec:intro}

Whether the human lifespan admits a finite upper bound remains a central empirical and methodological question in demography, actuarial science, and extreme value statistics. Analyses of international supercentenarian records by Rootz\'en and Zholud~\cite{RootzenZholud2017} and of Italian old-age cohorts by Barbi, Lagona, Marsili, Vaupel, and Wachter~\cite{Barbi2018} point toward an approximately constant force of mortality, called a mortality plateau, at the highest ages, suggesting the absence of a finite cap. By contrast, extreme value analyses of Dutch mortality data by Einmahl, Einmahl, and de~Haan~\cite{Einmahl2019} report evidence for a finite upper endpoint; Belzile, Davison, Gampe, Rootz\'en, and Zholud~\cite{Belzile2022} provide a comprehensive statistical review of these competing findings. More recently, Robben and Kleinow~\cite{RobbenKleinow2026} estimated upper endpoints stratified by observed socio-demographic covariates such as sex and marital status, documenting differences of several years across subpopulations.

Even within a stratum defined by identical observed covariates, however, individuals differ markedly in genetic endowment, health history, and physiological reserve. In demography, unobserved heterogeneity has traditionally been modeled through multiplicative frailty~\cite{Vaupel1979}, under which individual hazards remain finite at every age and mortality selection can generate a population plateau~\cite{MissovVaupel2015}. A complementary viewpoint, introduced by Huang, Maller, Milholland, and Ning~\cite{HuangMaller2021}, assigns each individual a finite but unobserved lifespan limit $\Omega$ drawn from a population distribution; in their mixture model, every individual is subject to a hard cap while the population survival function remains unbounded. The same authors~\cite{HuangMaller2022} describe lifetimes as individually finite but collectively unbounded, in a model that includes a mortality plateau. Once limits vary across individuals, the upper endpoint of the population lifetime distribution equals only the essential supremum of $\Omega$. Estimating a population endpoint therefore identifies the limit of the single most resilient individual (or the unboundedness of the support of $\Omega$), rather than where typical individual limits lie.

This paper studies the inverse problem: given the population survival function $S$ above a high threshold age, what can be concluded about the distribution of the unobserved individual lifespan limits $\Omega$? Instead of postulating a prior distribution for $\Omega$ as in~\cite{HuangMaller2021}, we invert the population mixture directly. Our analysis proceeds in two stages. First, under a parametric power-law form for individual survival near the limit, which corresponds to the generalized Pareto extreme-value family with negative shape parameter, we prove uniqueness of the limit distribution and obtain explicit closed-form inversions for exponential mixtures and generalized Pareto populations (Theorem~\ref{thm:exact}). As a consequence, the lifetimes observed in a population with a mortality plateau, or with any completely monotone survival curve, do not distinguish finite individual limits from unbounded lifetimes (Corollary~\ref{cor:test}). Second, removing all parametric assumptions on the individual distributions, we draw on the theory of multiply monotone functions initiated by Williamson~\cite{Williamson1956} and cast in its modern inversion form by McNeil and Ne\v{s}lehov\'a~\cite{McNeilNeslehova2009} to establish sharp nonparametric lower bounds on $\PP(\Omega>x)$ and $\EE[\Omega]$ whenever individual survival curves are $(k+1)$-monotone (Theorem~\ref{thm:bound}). The case $k=1$ requires that individual densities are nonincreasing, which excludes individuals whose mortality increases quickly. Theorem~\ref{thm:power} replaces this requirement by a one-parameter family of weaker conditions, indexed by an exponent $a>0$, and gives a lower bound for each of them. For $a\le1$, this bound is the best one that can be deduced from $S$. For $a>1$, it is the best one that depends only on $S(x)$ and on the density at $x$.

The idea of the bounds can be seen in the simplest case. Suppose that the remaining lifetime of an individual has a nonincreasing density $f_{\mathrm{ind}}$. If the limit of this individual exceeds $x$, then the probability of death before $x$ is at least $x\,f_{\mathrm{ind}}(x)$, the area of a rectangle under the graph of the density (Figure~\ref{fig:idea}). Hence $s(x)+x\,f_{\mathrm{ind}}(x)\le1$. If the limit is at most $x$, both terms are zero. In all cases, $s(x)+x\,f_{\mathrm{ind}}(x)\le\ind{\{\Omega>x\}}$. Averaging over the population gives $\PP(\Omega>x)\ge S(x)+x\,f(x)$, where $f$ is the population density. The right-hand side is observable.

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{axis}[illustration, width=10cm, height=5.6cm, xlabel={time $t$ after the threshold}, ylabel={individual density}, xmin=0, xmax=10.6, ymin=0, ymax=0.27, xtick={4,10}, xticklabels={$x$,$\Omega$}, ytick={0.09}, yticklabels={$f_{\mathrm{ind}}(x)$}, grid=none]
\addplot[draw=none, fill=black!12, domain=0:4, samples=2] {0.09} \closedcycle;
\addplot[draw=none, fill=seriesone!45, domain=4:10, samples=40] {0.25*(1-x/10)^2} \closedcycle;
\addplot[black, thick, domain=0:10, samples=80] {0.25*(1-x/10)^2};
\addplot[black!60, dashed, thin] coordinates {(0,0.09) (4,0.09) (4,0)};
\node[font=\footnotesize] at (axis cs:2,0.045) {$x\,f_{\mathrm{ind}}(x)$};
\node[font=\footnotesize] at (axis cs:5.5,0.02) {$s(x)$};
\end{axis}
\end{tikzpicture}
\caption{Idea of the lower bound, for one individual whose limit $\Omega$ exceeds $x$. The curve is a nonincreasing density of the remaining lifetime, here $\frac14(1-t/10)^2$ up to a normalization. The light rectangle and the dark tail do not overlap and lie under the curve, so the sum of their areas is at most $1$.}\label{fig:idea}
\end{figure}

\paragraph{Relation to earlier work.} The mathematical tools for Theorem~\ref{thm:exact} are known. A lifetime with survival function $(1-t/\Omega)_+^a$ is a product $\Omega B$, where $B$ has a beta distribution and is independent of $\Omega$. For integer exponents, such products are the multiply monotone distributions of Williamson~\cite{Williamson1956}; Lef\`evre and Loisel~\cite{LefevreLoisel2013} study them with applications in insurance. For general exponents, Pakes and Navarro~\cite{PakesNavarro2007} and Hashorva~\cite{Hashorva2010} recover the distribution of the factor $\Omega$ from that of the product by fractional integrals; Hashorva also treats the gamma case. We include short proofs because we need the explicit distributions. The new elements are the interpretation of the factor as an individual limit, the comparison with the true limits when the individual distributions are arbitrary (Theorems~\ref{thm:bound} and~\ref{thm:power}), and the convexity criterion for exponents smaller than $1$ (Proposition~\ref{prop:mixture}). We are not aware of an earlier version of this criterion.

\section{Model, exact inversion, and non-identifiability}\label{sec:inversion}

Fix a high threshold age and let $T\in\oointerval0{+\infty}$ denote the remaining lifetime after that threshold of an individual drawn at random from the population alive at that age. The population survival function is $S(t)\defeq\PP(T>t)$ for $t\ge0$, with $S(0)=1$ and $\lim_{t\to+\infty}S(t)=0$. Let $Z$ be a random element (taking values in a measurable space $\mathcal Z$) representing all observed and unobserved characteristics of the individual.

\begin{definition}[Individual lifespan limit and power-law representation]\label{def:model}
Conditional on the individual characteristics $Z$, let $s(t)\defeq\PP(T>t\mid Z)$ ($t\ge0$) be the individual remaining-lifetime survival function, so that $S(t)=\EE[s(t)]$. The \emph{individual lifespan limit} is the upper endpoint
\[\Omega\defeq\inf\{t>0:s(t)=0\}\in\ocinterval0{+\infty},\]
with the convention $\inf\emptyset=+\infty$. Because $s$ is right-continuous and nonincreasing, $s(t)=0$ if and only if $t\ge\Omega$; since $\PP(T>0)=1$, we have $s(0)=1$ and hence $\Omega>0$ almost surely.

For a fixed exponent $a>0$, we say that $S$ admits a \emph{representation with exponent $a$} if there exists a finite random variable $\Omega\in\oointerval0{+\infty}$ such that the individual survival functions
\begin{equation}\label{eq:individual}
s(t)=\Big(1-\frac t\Omega\Big)_+^a,\qquad t\ge0,
\end{equation}
satisfy $S(t)=\EE[(1-t/\Omega)_+^a]$ for all $t\ge0$, where $u_+\defeq\max(u,0)$.
\end{definition}

The limit of an individual depends on what $Z$ contains. If $Z$ contains nothing, then $s=S$, and $\Omega$ is the upper endpoint of the population. If $Z$ contains enough information to determine the age at death, then $\Omega=T$. Between these extremes, $\Omega$ is the longest remaining lifetime that is possible for an individual with characteristics $Z$. The assumptions on $s$ made below therefore also restrict the choice of $Z$.

Two structural facts follow directly from Definition~\ref{def:model} without further assumptions on $s$. First, because $s(x)\le\ind{\{\Omega>x\}}$ for every $x>0$, taking expectations yields the trivial lower bound $\PP(\Omega>x)\ge S(x)$. Second, because $s(t)\ge0$, we have $S(t)=0$ if and only if $s(t)=0$ almost surely, that is, $\Omega\le t$ almost surely; hence the population upper endpoint satisfies $\tau_S\defeq\inf\{t>0:S(t)=0\}=\operatorname{ess\,sup}\Omega$.

Under the parametric specification~\eqref{eq:individual}, an individual with limit $\Omega<+\infty$ faces the force of mortality $\mu_{\mathrm{ind}}(t)=-s'(t)/s(t)=a/(\Omega-t)$ on $\cointerval0\Omega$, which diverges to $+\infty$ as $t\uparrow\Omega$. Equivalently, conditional on $\Omega$, the remaining lifetime follows a generalized Pareto distribution with scale $\Omega/a$ and negative shape parameter $-1/a$, the canonical extreme-value model for exceedances approaching a finite endpoint. The exponent $a$ measures how early death occurs compared with the limit: the conditional mean of $T$ given $\Omega$ is $\Omega/(a+1)$, that is, half of the limit for $a=1$ and one ninth of it for $a=8$. Throughout the paper, for $b,c,\lambda>0$, we write $\Gamma(b,\lambda)$ for the gamma distribution with shape $b$ and rate $\lambda$, with density $\lambda^by^{b-1}e^{-\lambda y}/\Gamma(b)$ on $\oointerval0{+\infty}$, and abbreviate $\Gamma(b)\defeq\Gamma(b,1)$; we write $\mathrm B(b,c)$ for the beta distribution on $\oointerval01$ with density $\frac{\Gamma(b+c)}{\Gamma(b)\Gamma(c)}\,u^{b-1}(1-u)^{c-1}$.

\begin{example}[Exponential mortality from uniform individual lifetimes]\label{ex:exp-unif}
Before the general inversion theorem, we show on an example how a constant population hazard can arise when every individual has a finite limit. Take $a=1$ in~\eqref{eq:individual}, so that an individual with limit $\omega$ has a uniform remaining lifetime on $\oointerval0\omega$, with survival function $s(t)=(1-t/\omega)_+$. If individual limits follow $\Omega\sim\Gamma(2,\lambda)$ with density $\lambda^2\omega e^{-\lambda\omega}$ on $\oointerval0{+\infty}$, then substituting $u=\omega-t$ gives, for every $t\ge0$,
\[
S(t)=\int_t^{+\infty}\Big(1-\frac t\omega\Big)\,\lambda^2\omega e^{-\lambda\omega}\,d\omega
=\lambda^2 e^{-\lambda t}\int_0^{+\infty} u e^{-\lambda u}\,du
=e^{-\lambda t}.
\]
Thus a cohort of individuals whose survival curves are linear and bounded aggregates to an exact exponential population with constant force of mortality $\lambda$. Furthermore, for any age $x>0$, the joint density of $\Omega$ on the survival event $\{T>x\}$ is $(1-x/\omega)\lambda^2\omega e^{-\lambda\omega}=e^{-\lambda x}\cdot\lambda^2(\omega-x)e^{-\lambda(\omega-x)}$ ($\omega>x$). Dividing by $S(x)=e^{-\lambda x}$ shows that among survivors at age $x$, the remaining limit $\Omega-x$ still has the distribution $\Gamma(2,\lambda)$: mortality selection eliminates individuals with smaller limits at the rate that keeps the distribution of the remaining limits invariant.
\end{example}

Theorem~\ref{thm:exact} generalizes this mechanism to arbitrary exponents $a>0$, establishes uniqueness of the limit distribution, and gives closed-form inversions for exponential mixtures and generalized Pareto populations.

\begin{mainresult}
\begin{theorem}[Exact distribution of individual limits]\label{thm:exact}
Let $a>0$.
\begin{enumerate}
\item[\textup{(i)}] For every survival function $S$, there is at most one distribution of $\Omega$ that gives a representation with exponent $a$. Whenever it exists, it satisfies $\EE[\Omega]=(a+1)\,\EE[T]$.
\item[\textup{(ii)}] If $S(t)=\EE[e^{-\Lambda t}]$ for a random variable $\Lambda\in\oointerval0{+\infty}$, then a representation exists for every $a>0$, and $\Omega$ has the distribution of $Y/\Lambda$, where $Y\sim\Gamma(a+1)$ is independent of $\Lambda$. In particular, when $S(t)=e^{-\lambda t}$ with $\lambda>0$, the limits follow $\Gamma(a+1,\lambda)$, and for every age $x>0$ the remaining limit $\Omega-x$ of individuals surviving to $x$ has the same distribution $\Gamma(a+1,\lambda)$.
\item[\textup{(iii)}] If $S(t)=(1-t/\tau)_+^A$ with $\tau,A>0$, then a representation exists if and only if $a\le A$. For $a=A$ one has $\Omega=\tau$ almost surely; for $a<A$, the ratio $\Omega/\tau$ follows $\mathrm B(a+1,A-a)$. In all cases with $a\le A$,
\begin{equation}\label{eq:mean}
\EE[\Omega]=\frac{a+1}{A+1}\,\tau .
\end{equation}
\item[\textup{(iv)}] If $S$ admits a representation with exponent $a$ and limit $\Omega_a$, then it admits one for every $a'\in\oointerval0a$, and $\Omega_{a'}$ has the distribution of $\Omega_aY'$, where $Y'\sim\mathrm B(a'+1,a-a')$ is independent of $\Omega_a$. In particular, $\Omega_{a'}$ is stochastically smaller than $\Omega_a$: $\PP(\Omega_{a'}>x)\le\PP(\Omega_a>x)$ for all $x>0$, with strict inequality whenever $\PP(\Omega_a>x)>0$.
\end{enumerate}
\end{theorem}
\end{mainresult}

Part~(iii) clarifies the interpretation of extreme-value estimates for a population or a socio-demographic group: an estimated generalized Pareto endpoint $\tau$ captures only the largest individual limit, whereas the mean individual limit~\eqref{eq:mean} can be much smaller whenever the population exponent $A=-1/\xi$ (with shape parameter $\xi<0$) exceeds the individual exponent $a$. Conversely, part~(ii) shows that a plateau of the population force of mortality, with an unbounded population lifetime distribution, is compatible with finite limits for all individuals. In that case, lifetime observations alone carry no statistical information on whether individual limits exist.

\begin{mainresult}
\begin{corollary}[Statistical non-identifiability of individual limits]\label{cor:test}
Let $S(t)=\EE[e^{-\Lambda t}]$ with $\Lambda\in\oointerval0{+\infty}$, and let $a>0$. Consider two populations: in the first, every individual has a constant force of mortality drawn from the distribution of $\Lambda$, so that $\Omega=+\infty$ almost surely; in the second, every individual has a finite limit drawn from the distribution of $Y/\Lambda$ (with $Y\sim\Gamma(a+1)$ independent of $\Lambda$) and conditional survival function~\eqref{eq:individual}. For every sample size $n\ge1$, the observed lifetimes of $n$ independent individuals have the same joint distribution in both populations. Consequently, every statistical test for the existence of finite individual limits rejects with the same probability under both populations.
\end{corollary}
\end{mainresult}

Without a condition on the individuals, such a statement would be trivial, since every survival function $S$ is obtained from the population with $T=\Omega$, in which each individual dies at a known age. In both populations of Corollary~\ref{cor:test}, the individual survival functions are continuous, and every individual lifetime has a density. The corollary concerns samples with one lifetime per individual and independent individuals. It says nothing about data on relatives, whose limits may be dependent. Corollary~\ref{cor:test2} extends the conclusion to populations without a plateau.

\begin{remark}[Unidentifiability of $a$, stochastic ordering, and censoring]\label{rem:identifiability}
By Theorem~\ref{thm:exact}\,(iv), if $S$ admits a representation with exponent $a$, it admits one for every smaller exponent $a'\in\oointerval0a$, with a strictly smaller limit in the usual stochastic order. The lifetime data can give an upper bound for the exponent, such as $a\le A$ in part~(iii), but no positive lower bound. The value of $a$ must therefore be treated as an external biological assumption or as a sensitivity parameter.

Corollary~\ref{cor:test} extends to right-censored or left-truncated data if the censoring time and the truncation time are independent of $(T,Z)$. The distribution of the observed sample then depends on the population only through $S$, and it is the same in both populations.
\end{remark}

\begin{remark}[Frailty models versus random-limit models]\label{rem:frailty}
In classical frailty models~\cite{Vaupel1979,MissovVaupel2015}, unobserved heterogeneity multiplies the individual hazard, so $\Omega=+\infty$ for every individual, and mortality selection can flatten the population hazard into a plateau. Huang, Maller, Milholland, and Ning~\cite{HuangMaller2021} use random limits instead. By Theorem~\ref{thm:exact}\,(ii) and Corollary~\ref{cor:test}, the two models cannot be distinguished for exponential mixtures. Every such mixture is generated by heterogeneous constant hazards without limits. It is also generated by heterogeneous finite limits, where the selection of individuals with large limits compensates the increase of the individual hazard $a/(\Omega-t)$. Whereas~\cite{HuangMaller2021} specify a parametric prior on individual parameters and fit the resulting mixture, Theorem~\ref{thm:exact} determines the limit distribution directly by inverting $S$.
\end{remark}

\section{Lower bounds without a parametric model}\label{sec:bounds}

Because neither the parametric form~\eqref{eq:individual} nor the exponent $a$ can be identified from lifetime data alone, we next ask what can be inferred when individual survival functions are allowed to be arbitrary and to vary in shape from one individual to another. Without any qualitative regularity on individual mortality, only the trivial bound $\PP(\Omega>x)\ge S(x)$ survives (see Example~\ref{ex:nonmonotone} below). The $(k+1)$-monotonicity of the individual survival curves, defined next, yields a sharp lower bound.

\begin{definition}[$(k+1)$-monotone survival function]\label{def:kmonotone}
Let $k\ge1$ be an integer. A function $s\colon\oointerval0{+\infty}\to\R$ is called \emph{$(k+1)$-monotone} if it is $(k-1)$-times differentiable on $\oointerval0{+\infty}$ and, for every $j\in\{0,1,\dots,k-1\}$, the function $(-1)^js^{(j)}$ is nonnegative, nonincreasing, and convex on $\oointerval0{+\infty}$.
\end{definition}

Since $(-1)^{k-1}s^{(k-1)}$ is convex on $\oointerval0{+\infty}$, its right-hand derivative exists and is finite everywhere on $\oointerval0{+\infty}$, so the right-hand $k$-th derivative $s^{(k)}$ is well defined with $(-1)^ks^{(k)}\ge0$ nonincreasing. The baseline case $k=1$ ($2$-monotonicity) simply requires $s$ to be nonincreasing and convex on $\oointerval0{+\infty}$, which holds if and only if the individual remaining lifetime has a nonincreasing density $f_{\mathrm{ind}}=-s'$ on $\oointerval0{+\infty}$. When $s$ is continuous on $\oointerval0{+\infty}$ and has a differentiable force of mortality $\mu_{\mathrm{ind}}=f_{\mathrm{ind}}/s$ on $\oointerval0\Omega$, differentiating $f_{\mathrm{ind}}=\mu_{\mathrm{ind}}s$ yields $f_{\mathrm{ind}}'=(\mu_{\mathrm{ind}}'-\mu_{\mathrm{ind}}^2)s$, so $2$-monotonicity is equivalent to the hazard-slope condition
\[
\mu_{\mathrm{ind}}'(t)\le\mu_{\mathrm{ind}}(t)^2,\qquad t\in\oointerval0\Omega.
\]
An individual's force of mortality may thus increase, and even tend to infinity at a finite limit, provided that its slope does not exceed the square of its level. This condition is natural above an advanced threshold age, where mortality is already high. Higher orders $k\ge2$ impose corresponding convexity conditions on the alternating derivatives $(-1)^js^{(j)}$. Within the parametric family~\eqref{eq:individual}, direct differentiation shows that $s(t)=(1-t/\omega)_+^a$ is $(k+1)$-monotone on $\oointerval0{+\infty}$ if and only if $a\ge k$: for $0\le j\le k-1$, $(-1)^js^{(j)}(t)$ is proportional to $(1-t/\omega)_+^{a-j}$, which is continuously differentiable across $\omega$ for $j\le k-2$ and convex on $\oointerval0{+\infty}$ for $j=k-1$ if and only if $a-k+1\ge1$.

\begin{mainresult}
\begin{theorem}[Sharp nonparametric lower bound]\label{thm:bound}
Let $k\ge1$ be an integer, and suppose that almost every individual survival function $s$ is $(k+1)$-monotone on $\oointerval0{+\infty}$; otherwise the individual distributions are arbitrary and may differ in shape across individuals. Then $S$ is itself $(k+1)$-monotone, and for every $x>0$,
\begin{equation}\label{eq:bound}
\PP(\Omega>x)\ge\sum_{j=0}^k\frac{(-x)^j}{j!}\,S^{(j)}(x),
\end{equation}
where $S^{(k)}$ is the right-hand derivative of $S^{(k-1)}$. Moreover,
\[
\EE[\Omega]\ge(k+1)\,\EE[T].
\]
Both bounds are sharp: for every population survival function $S$ arising from $(k+1)$-monotone individual survival functions, there exists a population of $(k+1)$-monotone individuals with survival function $S$ for which equality holds in~\eqref{eq:bound} simultaneously for all $x>0$ (and in $\EE[\Omega]\ge(k+1)\,\EE[T]$), namely the representation of $S$ with exponent $a=k$.
\end{theorem}
\end{mainresult}

For $k=1$, letting $f=-S'$ be the right-continuous population density and $\mu=f/S$ the population force of mortality (where $S(x)>0$), Theorem~\ref{thm:bound} simplifies to
\begin{equation}\label{eq:k1}
\PP(\Omega>x)\ge S(x)+x\,f(x)=S(x)\,\big(1+x\,\mu(x)\big),\qquad\EE[\Omega]\ge2\,\EE[T].
\end{equation}
Thus the proportion of individuals who could potentially survive past $x$ is at least $1+x\mu(x)$ times the proportion who actually do so. The right-hand side of~\eqref{eq:k1} depends only on observable population mortality: it requires the survival function and the density at $x$. The inequality itself rests on an assumption about individuals that lifetimes cannot verify, and Example~\ref{ex:nonmonotone} shows that only $S(x)$ remains without it. The bound also depends on the threshold age, because $x$ is measured from it. A higher threshold makes the assumption more plausible, since the force of mortality is then larger, but it reduces the factor $1+x\mu(x)$ at a given age.

\section{Individuals with rapidly increasing mortality}\label{sec:power}

The condition $\mu_{\mathrm{ind}}'\le\mu_{\mathrm{ind}}^2$ fails for an individual whose mortality is still low and increases quickly. In the Gompertz model, $\mu_{\mathrm{ind}}'=\theta\mu_{\mathrm{ind}}$ with $\theta$ close to $0.1$ per year, and the condition holds only from the age at which $\mu_{\mathrm{ind}}$ reaches $\theta$, that is, an annual force of mortality of about $10\%$. A weaker condition is $\mu_{\mathrm{ind}}'\le\mu_{\mathrm{ind}}^2/a$ with $a<1$. Equality holds for $\mu_{\mathrm{ind}}(t)=a/(\omega-t)$, that is, for $s(t)=(1-t/\omega)_+^a$, and then $s^{1/a}$ is a linear function up to $\omega$. This suggests the following formulation. We fix a real number $a>0$ and assume that the function $s^{1/a}$ is convex on $\oointerval0{+\infty}$. If $s$ is continuous on $\oointerval0{+\infty}$, in particular at $\Omega$, and has a differentiable force of mortality $\mu_{\mathrm{ind}}$ on $\oointerval0\Omega$, then two differentiations of $s^{1/a}$ show that this convexity is equivalent to
\begin{equation}\label{eq:slope}
\mu_{\mathrm{ind}}'(t)\le\frac{\mu_{\mathrm{ind}}(t)^2}a,\qquad t\in\oointerval0\Omega .
\end{equation}
Equality holds for the power-law survival functions~\eqref{eq:individual}. The smaller $a$ is, the weaker the condition becomes, since $s^{1/a'}=(s^{1/a})^{a/a'}$ is convex for $a'\in\oointerval0a$. For $a=1$, the condition states that the individual density is nonincreasing. If $a=k$ is an integer, every $(k+1)$-monotone survival function satisfies it (Lemma~\ref{lem:minkowski}).

\begin{mainresult}
\begin{theorem}[Lower bounds for every exponent]\label{thm:power}
Let $a>0$, and suppose that $s^{1/a}$ is convex on $\oointerval0{+\infty}$ for almost every individual survival function $s$; otherwise the individual distributions are arbitrary.
\begin{enumerate}
\item[\textup{(i)}] $\EE[\Omega]\ge(a+1)\,\EE[T]$.
\item[\textup{(ii)}] Let $0<a\le1$. Then $S$ admits a representation with exponent $a$, and its limit $\Omega_a$ satisfies
\begin{equation}\label{eq:power}
\PP(\Omega>x)\ge\PP(\Omega_a>x)\qquad\text{for every }x>0 .
\end{equation}
If $a<1$ and $\EE[T^{1-a}]<+\infty$, then the function $G(t)\defeq\int_t^{+\infty}(u-t)^{-a}S(u)\,du$ is finite and convex on $\oointerval0{+\infty}$, and
\begin{equation}\label{eq:weyl}
\PP(\Omega_a>x)=\frac{\sin(\pi a)}{\pi a}\int_{\oointerval x{+\infty}}w^a\,G''(dw),
\end{equation}
where $G''$ is the measure given by the second derivative of $G$.
\item[\textup{(iii)}] Let $a\ge1$. Then $S$ is convex, and for every $x>0$ with $S(x)>0$, with $f(x)=-S'(x)$ and $\mu(x)=f(x)/S(x)$, where $S'$ is the right-hand derivative,
\begin{equation}\label{eq:tangent}
\PP(\Omega>x)\ge S(x)\Big(1+\frac{x\,\mu(x)}a\Big)^a .
\end{equation}
\end{enumerate}
The bounds in \textup{(i)} and \textup{(ii)} are sharp: for every $S$ that admits a representation with exponent $a$, the population with survival functions~\eqref{eq:individual} and limits $\Omega_a$ satisfies the assumption and gives equality in \textup{(i)}, and, if $a\le1$, in~\eqref{eq:power} for all $x>0$ simultaneously. The bound~\eqref{eq:tangent} is the best one that depends only on $S(x)$ and $f(x)$.
\end{theorem}
\end{mainresult}

In part~(ii), the function $G$ transforms $(w-t)_+^a$ into a multiple of $(w-t)_+$, whose second derivative is a unit mass at $w$. The second derivative of $G$ therefore gives the distribution of $\Omega_a$. If $\EE[T^{1-a}]=+\infty$, the variable $\Omega_a$ still exists, but formula~\eqref{eq:weyl} is not available.

For $a=1$, both \textup{(ii)} and \textup{(iii)} reduce to~\eqref{eq:k1}. Part~(ii) shows what survives when individual densities are allowed to increase: the population with exponent $a$ in Theorem~\ref{thm:exact} is extremal in the class defined by~\eqref{eq:slope}. For the exponential population $S(t)=e^{-\lambda t}$, the bound is the survival function of $\Gamma(a+1,\lambda)$, by Theorem~\ref{thm:exact}\,(ii). As $a\downarrow0$, this survival function decreases to $S(x)$, and the bound becomes the trivial one. In part~(iii), only the density of the population is needed, whereas~\eqref{eq:bound} uses $k$ derivatives of $S$.

The word ``sharp'' has two meanings in Theorem~\ref{thm:power}. For $a\le1$, the bound~\eqref{eq:power} is attained for the given function $S$, at all $x$ simultaneously. For $a>1$, the bound~\eqref{eq:tangent} is optimal at a fixed $x$ among all populations with the same values of $S(x)$ and $f(x)$, but it is not attained at all $x$ simultaneously. For $S(t)=e^{-t}$ and $a=2$, its right-hand side is $e^{-x}(1+x/2)^2$, whose integral is $2.5$, whereas part~(i) gives $\EE[\Omega]\ge3$. For $a>1$, equality in part~(i) is also not available for every $S$. Let $a=2$ and suppose that all individuals have the survival function $s=h^2$ with $h(t)=\frac12(1-t)_++\frac12(1-\frac t2)_+$. Then $s^{1/2}$ is convex, but $-s'$ jumps from $\frac38$ to $\frac18$ at $t=1$, so $s$ is not $3$-monotone and has no representation with exponent $2$. The best lower bound for $\PP(\Omega>x)$ that uses the whole function $S$ is not known to us for noninteger or integer $a>1$ under the assumption of Theorem~\ref{thm:power}.

The representation with $a\le1$ also extends Corollary~\ref{cor:test} to populations whose mortality increases.

\begin{corollary}[Non-identifiability without a plateau]\label{cor:test2}
Let $a\in\ocinterval01$, and let $S$ be a survival function with $S>0$ on $\oointerval0{+\infty}$ and $S^{1/a}$ convex on $\oointerval0{+\infty}$. Consider two populations: in the first, every individual has the survival function $S$, so that $\Omega=+\infty$ almost surely; in the second, the individuals have the survival functions~\eqref{eq:individual} and the finite limits $\Omega_a$ of Theorem~\ref{thm:power}\,\textup{(ii)}. Both populations satisfy the assumption of Theorem~\ref{thm:power}. For every $n\ge1$, the lifetimes of $n$ independent individuals have the same joint distribution in both populations.
\end{corollary}
\begin{proof}
The first population satisfies the assumption by hypothesis. By Theorem~\ref{thm:power}\,(ii) applied to it, $S$ admits a representation with exponent $a$, and its limit $\Omega_a$ is finite. The functions $(1-t/\omega)_+$ are convex, so the second population satisfies the assumption as well. A single lifetime has the survival function $S$ in both populations, and the lifetimes are independent.
\end{proof}

For a Gompertz population with force of mortality $m\,e^{\theta t}$, the condition of Corollary~\ref{cor:test2} is $m\ge a\theta$, by~\eqref{eq:slope}. Hence an observed exponential increase of mortality does not exclude finite individual limits, and does not prove them.

\begin{example}[Gompertz mortality]\label{ex:gompertz}
Suppose that every individual has a Gompertz force of mortality $\mu_{\mathrm{ind}}(t)=m\,e^{\theta t}$ up to some random age, after which it may be arbitrary as long as~\eqref{eq:slope} holds and the force of mortality has no upward jump. On the Gompertz part, \eqref{eq:slope} means $\mu_{\mathrm{ind}}(t)\ge a\theta$, so it suffices to check it at the threshold age. With $\theta=0.1$, the exponent $a=1$ requires $m\ge0.1$, and $a=\frac12$ requires $m\ge0.05$. Since mortality doubles in $\log(2)/\theta\approx6.9$ years, the threshold age can be chosen about $7$ years lower with $a=\frac12$ than with $a=1$.

Figure~\ref{fig:gompertz} shows a population whose survival function is $S(t)=\exp(-\frac{m}{\theta}(e^{\theta t}-1))$ with $m=0.06$ and $\theta=0.1$, values chosen for illustration of mortality above the age of $80$. The mean remaining lifetime is $8.3$ years. The function $S$ is not convex near $0$, so no population of individuals with nonincreasing densities has this survival function, and Theorem~\ref{thm:bound} does not apply. Theorem~\ref{thm:power}\,(ii) applies if every individual satisfies~\eqref{eq:slope}; such populations exist at least for $a\le0.6$, since then $S^{1/a}$ is convex. With $a=\frac12$, the mean individual limit is at least $12.4$ years after the threshold. The proportion of individuals whose limit exceeds $20$ years, that is, an age of $100$ years, is at least $7.8\%$, whereas $2.2\%$ of the population survives to that age. These numbers are lower bounds, and the true limits may be much larger. The bound therefore teaches two things: the individuals whose limit exceeds $100$ are at least $3.6$ times as numerous as the survivors to $100$, and, for $a\le0.6$, the assumption~\eqref{eq:slope} gives no upper bound for the limits (Remark~\ref{rem:upper}).
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{axis}[illustration, width=11cm, height=6.6cm, xlabel={years $x$ after the threshold}, ylabel={proportion}, xmin=0, xmax=30, ymin=0, ymax=1, legend style={at={(0.97,0.97)}, anchor=north east}]
\addplot[reference] coordinates {(0,1.00000) (0.5,0.96971) (1,0.93885) (1.5,0.90746) (2,0.87560) (2.5,0.84331) (3,0.81065) (3.5,0.77768) (4,0.74446) (4.5,0.71107) (5,0.67758) (5.5,0.64407) (6,0.61063) (6.5,0.57734) (7,0.54430) (7.5,0.51161) (8,0.47935) (8.5,0.44763) (9,0.41654) (9.5,0.38619) (10,0.35666) (10.5,0.32805) (11,0.30044) (11.5,0.27392) (12,0.24856) (12.5,0.22443) (13,0.20158) (13.5,0.18006) (14,0.15991) (14.5,0.14116) (15,0.12381) (15.5,0.10786) (16,0.09331) (16.5,0.08012) (17,0.06826) (17.5,0.05768) (18,0.04833) (18.5,0.04012) (19,0.03299) (19.5,0.02686) (20,0.02164) (20.5,0.01724) (21,0.01357) (21.5,0.01056) (22,0.00811) (22.5,0.00614) (23,0.00459) (23.5,0.00338) (24,0.00244) (24.5,0.00174) (25,0.00122) (25.5,0.00084) (26,0.00057) (26.5,0.00037) (27,0.00024) (27.5,0.00015) (28,0.00009) (28.5,0.00006) (29,0.00003) (29.5,0.00002) (30,0.00001)};
\addplot[seriesone, series] coordinates {(0,1.00000) (0.5,0.99144) (1,0.97912) (1.5,0.96448) (2,0.94788) (2.5,0.92952) (3,0.90952) (3.5,0.88797) (4,0.86496) (4.5,0.84055) (5,0.81484) (5.5,0.78790) (6,0.75982) (6.5,0.73070) (7,0.70065) (7.5,0.66979) (8,0.63823) (8.5,0.60611) (9,0.57359) (9.5,0.54079) (10,0.50789) (10.5,0.47504) (11,0.44240) (11.5,0.41015) (12,0.37844) (12.5,0.34745) (13,0.31732) (13.5,0.28822) (14,0.26026) (14.5,0.23359) (15,0.20831) (15.5,0.18452) (16,0.16229) (16.5,0.14169) (17,0.12273) (17.5,0.10544) (18,0.08980) (18.5,0.07579) (19,0.06336) (19.5,0.05244) (20,0.04294) (20.5,0.03478) (21,0.02784) (21.5,0.02201) (22,0.01718) (22.5,0.01323) (23,0.01004) (23.5,0.00751) (24,0.00553) (24.5,0.00400) (25,0.00285) (25.5,0.00199) (26,0.00136) (26.5,0.00092) (27,0.00060) (27.5,0.00039) (28,0.00024) (28.5,0.00015) (29,0.00009) (29.5,0.00005) (30,0.00003)};
\addplot[seriestwo, series] coordinates {(0,1.00000) (0.5,0.99839) (1,0.99511) (1.5,0.99041) (2,0.98428) (2.5,0.97668) (3,0.96756) (3.5,0.95685) (4,0.94451) (4.5,0.93048) (5,0.91473) (5.5,0.89723) (6,0.87797) (6.5,0.85694) (7,0.83417) (7.5,0.80969) (8,0.78355) (8.5,0.75584) (9,0.72664) (9.5,0.69608) (10,0.66429) (10.5,0.63143) (11,0.59768) (11.5,0.56322) (12,0.52828) (12.5,0.49306) (13,0.45781) (13.5,0.42276) (14,0.38815) (14.5,0.35422) (15,0.32120) (15.5,0.28931) (16,0.25874) (16.5,0.22970) (17,0.20232) (17.5,0.17675) (18,0.15308) (18.5,0.13138) (19,0.11168) (19.5,0.09398) (20,0.07826) (20.5,0.06444) (21,0.05245) (21.5,0.04217) (22,0.03347) (22.5,0.02620) (23,0.02022) (23.5,0.01538) (24,0.01151) (24.5,0.00847) (25,0.00613) (25.5,0.00435) (26,0.00303) (26.5,0.00207) (27,0.00138) (27.5,0.00090) (28,0.00058) (28.5,0.00036) (29,0.00022) (29.5,0.00013) (30,0.00007)};
\legend{$S(x)$, lower bound for $a=\frac14$, lower bound for $a=\frac12$}
\draw[black!55, dotted, thick] (axis cs:20,0) -- (axis cs:20,0.42);
\node[font=\footnotesize, anchor=south, align=center] at (axis cs:20.6,0.42) {age $100$: $2.2\%$ survive,\\ at least $7.8\%$ have a larger limit};
\end{axis}
\end{tikzpicture}
\caption{Gompertz population with force of mortality $0.06\,e^{0.1t}$ at $t$ years after the threshold. Dashed: population survival function. Solid: smallest possible proportion of individuals whose limit exceeds $x$, when every individual force of mortality $m$ satisfies $m'\le m^2/a$ with $a=\frac14$ or $a=\frac12$. The upper solid curve is the one for $a=\frac12$.}\label{fig:gompertz}
\end{figure}

\section{Discussion of the assumptions}\label{sec:discussion}

\begin{example}[Role of $(k+1)$-monotonicity]\label{ex:nonmonotone}
The shape assumption in Theorem~\ref{thm:bound} cannot be dropped, even when the population survival function $S$ is completely monotone. Take $S(t)=e^{-\lambda t}$ ($\lambda>0$), for which the right-hand side of~\eqref{eq:bound} equals $e^{-\lambda x}\sum_{j=0}^k(\lambda x)^j/j!$.

First, consider deterministic individual lifetimes $T=\Omega$, where each individual has survival function $s(t)=\ind{\cointerval0\Omega}(t)$ and $\Omega\sim\Gamma(1,\lambda)$. Here $s$ has a jump discontinuity at $\Omega$ and is therefore not $2$-monotone. Here $\PP(\Omega>x)=S(x)=e^{-\lambda x}$, which is strictly smaller than $S(x)+xf(x)=e^{-\lambda x}(1+\lambda x)$ for every $x>0$, and $\EE[\Omega]=\EE[T]<2\,\EE[T]$.

Second,~\eqref{eq:bound} can fail strictly even when every individual has a continuous, smooth remaining-lifetime distribution on $\oointerval0\Omega$. Fix any $a\in\oointerval0k$ and consider the population with individual survival functions $s(t)=(1-t/\Omega)_+^a$ and $\Omega=\Omega_a\sim\Gamma(a+1,\lambda)$, which still has population survival function $S(t)=e^{-\lambda t}$ by Theorem~\ref{thm:exact}\,(ii). As noted after Definition~\ref{def:kmonotone}, $s$ is not $(k+1)$-monotone (for $a\in\oointerval01$ its density is strictly increasing, violating $2$-monotonicity; for $k\ge2$ and $k-1\le a<k$ it is $k$-monotone but not $(k+1)$-monotone). Comparing $\Omega_a$ with $\Omega_k\sim\Gamma(k+1,\lambda)$ via Theorem~\ref{thm:exact}\,(iv) gives
\[
\PP(\Omega_a>x)<\PP(\Omega_k>x)=e^{-\lambda x}\sum_{j=0}^k\frac{(\lambda x)^j}{j!}
\]
for every $x>0$, together with $\EE[\Omega_a]=(a+1)\,\EE[T]<(k+1)\,\EE[T]$. Hence~\eqref{eq:bound} depends on $(k+1)$-monotonicity at the individual level. For $a\in\oointerval01$, this population is the extremal one of Theorem~\ref{thm:power}\,(ii).
\end{example}

\begin{remark}[Absence of a nonparametric upper bound and Williamson's theory]\label{rem:upper}
Theorem~\ref{thm:bound} has no counterpart in the other direction: under its assumptions, the trivial bound $\PP(\Omega>x)\le1$ for $x\in\oointerval0{\tau_S}$ cannot be improved. By the theorem, $S$ is itself $(k+1)$-monotone. The population in which every individual has the survival function $s=S$ therefore satisfies the assumptions, and all its limits are equal to $\tau_S\in\ocinterval0{+\infty}$.

The same argument applies to Theorem~\ref{thm:power} if $S$ is continuous and $S^{1/a}$ is convex, for instance if $S$ is a mixture of exponentials. For $a<1$, this condition can fail, and a nontrivial upper bound can then exist. Let $a\in\oointerval01$ and
\[
S(t)=\tfrac12(1-t)_+^a+\tfrac12\Bigl(1-\frac t2\Bigr)_+^a .
\]
Theorem~\ref{thm:power}\,(ii) gives $\PP(\Omega>1)\ge\PP(\Omega_a>1)=\frac12$. We show that $\PP(\Omega>1)=\frac12$ in every population that satisfies the assumptions. We have $S(1-h)-S(1)\sim\frac12h^a$ as $h\downarrow0$. The convex function $g=s^{1/a}$ satisfies $g(0)=1$ and $g(t)\le1-t/\Omega$ for $t\le\Omega$. If $\Omega\le1$, then $s(1-h)-s(1)\le h^a$. If $\Omega>1$, then $g(1-h)-g(1)\le h/(1-h)$ by convexity. Hence $(s(1-h)-s(1))/h^a$ is at most $(1-h)^{-a}$, and it tends to $0$ because $g(1)>0$. By dominated convergence, $\frac12\le\PP(\Omega\le1)$.

The inversion formula behind Theorem~\ref{thm:bound} goes back to Williamson's characterization of multiply monotone functions~\cite{Williamson1956}. McNeil and Ne\v{s}lehov\'a~\cite{McNeilNeslehova2009} established its probabilistic form for Archimedean copulas and $\ell_1$-norm symmetric distributions.
\end{remark}

\section{Numerical illustration}\label{sec:illustration}

Figure~\ref{fig:example} illustrates Theorems~\ref{thm:exact} and~\ref{thm:bound} for two stylized benchmark populations above a high threshold age.

The left panel considers an exponential population $S(x)=e^{-\lambda x}$ with constant force of mortality $\lambda=0.7\,\text{year}^{-1}$ (chosen for illustration), corresponding to a mean remaining lifetime of $\EE[T]=1/\lambda\approx1.43$ years. Under~\eqref{eq:individual}, Theorem~\ref{thm:exact}\,(ii) gives $\Omega\sim\Gamma(a+1,0.7)$, with mean individual limits $\EE[\Omega]=(a+1)/\lambda$ equal to $2.9$, $5.7$, and $12.9$ years after the threshold for $a=1$, $3$, and $8$, respectively. At $x=10$ years after the threshold, only $S(10)=e^{-7}\approx0.0009$ of the cohort survives, whereas the proportion of individuals whose limit exceeds $10$ years is $0.0073$ for $a=1$, $0.082$ for $a=3$, and $0.729$ for $a=8$. By Theorem~\ref{thm:bound}, the $a=1$ curve coincides identically with the sharp nonparametric lower bound~\eqref{eq:k1} for populations with nonincreasing individual densities; at $x=10$, the factor $1+x\mu(x)=1+10\times0.7=8$ already raises the minimum limit tail by nearly an order of magnitude above $S(10)$.

The right panel displays a generalized Pareto population $S(x)=(1-x/\tau)_+^A$ with finite endpoint $\tau=20$ years and exponent $A=10$ (shape parameter $-0.1$), whose mean remaining lifetime is $\tau/(A+1)\approx1.82$ years. By Theorem~\ref{thm:exact}\,(iii), the individual limits follow scaled beta distributions $\tau\,\mathrm B(a+1,10-a)$ for $a<10$, and~\eqref{eq:mean} yields mean individual limits of $3.6$, $7.3$, and $12.7$ years for $a=1$, $3$, and $6$, respectively, while the population endpoint is $\tau=20$. At $x=10$ years, $S(10)\approx0.0010$, whereas $\PP(\Omega>10)$ increases from $0.011$ (the nonparametric lower bound~\eqref{eq:k1} at $a=1$) to $0.172$ for $a=3$ and $0.828$ for $a=6$. Both panels display the stochastic ordering in $a$ from Theorem~\ref{thm:exact}\,(iv).

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{axis}[illustration, name=left, width=7.6cm, height=6.8cm, title={Population without limit}, xlabel={years $x$ after the threshold}, xmin=0, xmax=14, ymin=0, ymax=1, legend style={at={(0.5,-0.24)}, anchor=north, legend columns=4}]
\addplot[reference] coordinates {(0,1.00000) (0.2,0.86936) (0.4,0.75578) (0.6,0.65705) (0.8,0.57121) (1,0.49659) (1.2,0.43171) (1.4,0.37531) (1.6,0.32628) (1.8,0.28365) (2,0.24660) (2.2,0.21438) (2.4,0.18637) (2.6,0.16203) (2.8,0.14086) (3,0.12246) (3.2,0.10646) (3.4,0.09255) (3.6,0.08046) (3.8,0.06995) (4,0.06081) (4.2,0.05287) (4.4,0.04596) (4.6,0.03996) (4.8,0.03474) (5,0.03020) (5.2,0.02625) (5.4,0.02282) (5.6,0.01984) (5.8,0.01725) (6,0.01500) (6.2,0.01304) (6.4,0.01133) (6.6,0.00985) (6.8,0.00857) (7,0.00745) (7.2,0.00647) (7.4,0.00563) (7.6,0.00489) (7.8,0.00425) (8,0.00370) (8.2,0.00321) (8.4,0.00279) (8.6,0.00243) (8.8,0.00211) (9,0.00184) (9.2,0.00160) (9.4,0.00139) (9.6,0.00121) (9.8,0.00105) (10,0.00091) (10.2,0.00079) (10.4,0.00069) (10.6,0.00060) (10.8,0.00052) (11,0.00045) (11.2,0.00039) (11.4,0.00034) (11.6,0.00030) (11.8,0.00026) (12,0.00022) (12.2,0.00020) (12.4,0.00017) (12.6,0.00015) (12.8,0.00013) (13,0.00011) (13.2,0.00010) (13.4,0.00008) (13.6,0.00007) (13.8,0.00006) (14,0.00006)};
\addplot[seriesone, series] coordinates {(0,1.00000) (0.2,0.99107) (0.4,0.96740) (0.6,0.93301) (0.8,0.89109) (1,0.84420) (1.2,0.79435) (1.4,0.74312) (1.6,0.69171) (1.8,0.64106) (2,0.59183) (2.2,0.54453) (2.4,0.49948) (2.6,0.45691) (2.8,0.41694) (3,0.37961) (3.2,0.34493) (3.4,0.31282) (3.6,0.28322) (3.8,0.25601) (4,0.23108) (4.2,0.20829) (4.4,0.18751) (4.6,0.16861) (4.8,0.15145) (5,0.13589) (5.2,0.12181) (5.4,0.10909) (5.6,0.09762) (5.8,0.08728) (6,0.07798) (6.2,0.06962) (6.4,0.06211) (6.6,0.05537) (6.8,0.04934) (7,0.04393) (7.2,0.03910) (7.4,0.03478) (7.6,0.03092) (7.8,0.02748) (8,0.02441) (8.2,0.02167) (8.4,0.01923) (8.6,0.01706) (8.8,0.01512) (9,0.01341) (9.2,0.01188) (9.4,0.01052) (9.6,0.00931) (9.8,0.00824) (10,0.00730) (10.2,0.00645) (10.4,0.00571) (10.6,0.00504) (10.8,0.00446) (11,0.00394) (11.2,0.00348) (11.4,0.00307) (11.6,0.00271) (11.8,0.00240) (12,0.00211) (12.2,0.00186) (12.4,0.00165) (12.6,0.00145) (12.8,0.00128) (13,0.00113) (13.2,0.00099) (13.4,0.00088) (13.6,0.00077) (13.8,0.00068) (14,0.00060)};
\addplot[seriestwo, series] coordinates {(0,1.00000) (0.2,0.99999) (0.4,0.99980) (0.6,0.99907) (0.8,0.99737) (1,0.99425) (1.2,0.98930) (1.4,0.98221) (1.6,0.97276) (1.8,0.96079) (2,0.94627) (2.2,0.92924) (2.4,0.90978) (2.6,0.88806) (2.8,0.86427) (3,0.83864) (3.2,0.81143) (3.4,0.78289) (3.6,0.75329) (3.8,0.72289) (4,0.69194) (4.2,0.66067) (4.4,0.62931) (4.6,0.59807) (4.8,0.56712) (5,0.53663) (5.2,0.50675) (5.4,0.47759) (5.6,0.44925) (5.8,0.42184) (6,0.39540) (6.2,0.37001) (6.4,0.34568) (6.6,0.32246) (6.8,0.30034) (7,0.27934) (7.2,0.25946) (7.4,0.24066) (7.6,0.22294) (7.8,0.20627) (8,0.19062) (8.2,0.17596) (8.4,0.16224) (8.6,0.14943) (8.8,0.13749) (9,0.12637) (9.2,0.11605) (9.4,0.10646) (9.6,0.09758) (9.8,0.08936) (10,0.08177) (10.2,0.07475) (10.4,0.06829) (10.6,0.06233) (10.8,0.05685) (11,0.05182) (11.2,0.04720) (11.4,0.04296) (11.6,0.03907) (11.8,0.03551) (12,0.03226) (12.2,0.02929) (12.4,0.02657) (12.6,0.02409) (12.8,0.02183) (13,0.01978) (13.2,0.01790) (13.4,0.01620) (13.6,0.01465) (13.8,0.01324) (14,0.01196)};
\addplot[seriesthree, series] coordinates {(0,1.00000) (0.2,1.00000) (0.4,1.00000) (0.6,1.00000) (0.8,1.00000) (1,1.00000) (1.2,1.00000) (1.4,1.00000) (1.6,1.00000) (1.8,0.99999) (2,0.99998) (2.2,0.99997) (2.4,0.99993) (2.6,0.99988) (2.8,0.99979) (3,0.99966) (3.2,0.99947) (3.4,0.99919) (3.6,0.99880) (3.8,0.99827) (4,0.99757) (4.2,0.99666) (4.4,0.99550) (4.6,0.99406) (4.8,0.99228) (5,0.99013) (5.2,0.98755) (5.4,0.98449) (5.6,0.98092) (5.8,0.97680) (6,0.97207) (6.2,0.96670) (6.4,0.96066) (6.6,0.95392) (6.8,0.94645) (7,0.93824) (7.2,0.92926) (7.4,0.91952) (7.6,0.90900) (7.8,0.89772) (8,0.88568) (8.2,0.87289) (8.4,0.85938) (8.6,0.84517) (8.8,0.83028) (9,0.81477) (9.2,0.79865) (9.4,0.78198) (9.6,0.76480) (9.8,0.74715) (10,0.72909) (10.2,0.71066) (10.4,0.69192) (10.6,0.67292) (10.8,0.65371) (11,0.63434) (11.2,0.61487) (11.4,0.59534) (11.6,0.57580) (11.8,0.55631) (12,0.53689) (12.2,0.51761) (12.4,0.49850) (12.6,0.47959) (12.8,0.46093) (13,0.44255) (13.2,0.42448) (13.4,0.40674) (13.6,0.38936) (13.8,0.37237) (14,0.35578)};
\legend{$S(x)$, $a=1$, $a=3$, $a=8$}
\end{axis}
\begin{axis}[illustration, at={(left.outer east)}, anchor=outer west, xshift=2mm, width=7.6cm, height=6.8cm, title={Population with the limit $20$}, xlabel={years $x$ after the threshold}, xmin=0, xmax=20, ymin=0, ymax=1, legend style={at={(0.5,-0.24)}, anchor=north, legend columns=4}]
\addplot[reference] coordinates {(0,1.00000) (0.25,0.88180) (0.5,0.77633) (0.75,0.68235) (1,0.59874) (1.25,0.52446) (1.5,0.45858) (1.75,0.40025) (2,0.34868) (2.25,0.30317) (2.5,0.26308) (2.75,0.22782) (3,0.19687) (3.25,0.16976) (3.5,0.14606) (3.75,0.12538) (4,0.10737) (4.25,0.09173) (4.5,0.07817) (4.75,0.06644) (5,0.05631) (5.25,0.04760) (5.5,0.04012) (5.75,0.03372) (6,0.02825) (6.25,0.02359) (6.5,0.01964) (6.75,0.01629) (7,0.01346) (7.25,0.01109) (7.5,0.00909) (7.75,0.00743) (8,0.00605) (8.25,0.00490) (8.5,0.00395) (8.75,0.00317) (9,0.00253) (9.25,0.00201) (9.5,0.00159) (9.75,0.00125) (10,0.00098) (10.25,0.00076) (10.5,0.00058) (10.75,0.00045) (11,0.00034) (11.25,0.00026) (11.5,0.00019) (11.75,0.00014) (12,0.00010) (12.25,0.00008) (12.5,0.00005) (12.75,0.00004) (13,0.00003) (13.25,0.00002) (13.5,0.00001) (13.75,0.00001) (14,0.00001) (14.25,0.00000) (14.5,0.00000) (14.75,0.00000) (15,0.00000) (15.25,0.00000) (15.5,0.00000) (15.75,0.00000) (16,0.00000) (16.25,0.00000) (16.5,0.00000) (16.75,0.00000) (17,0.00000) (17.25,0.00000) (17.5,0.00000) (17.75,0.00000) (18,0.00000) (18.25,0.00000) (18.5,0.00000) (18.75,0.00000) (19,0.00000) (19.25,0.00000) (19.5,0.00000) (19.75,0.00000) (20,0.00000)};
\addplot[seriesone, series] coordinates {(0,1.00000) (0.25,0.99342) (0.5,0.97539) (0.75,0.94820) (1,0.91386) (1.25,0.87410) (1.5,0.83041) (1.75,0.78405) (2,0.73610) (2.25,0.68747) (2.5,0.63890) (2.75,0.59101) (3,0.54430) (3.25,0.49916) (3.5,0.45589) (3.75,0.41472) (4,0.37581) (4.25,0.33925) (4.5,0.30510) (4.75,0.27336) (5,0.24403) (5.25,0.21703) (5.5,0.19231) (5.75,0.16977) (6,0.14931) (6.25,0.13082) (6.5,0.11418) (6.75,0.09926) (7,0.08595) (7.25,0.07413) (7.5,0.06366) (7.75,0.05445) (8,0.04636) (8.25,0.03929) (8.5,0.03315) (8.75,0.02784) (9,0.02326) (9.25,0.01933) (9.5,0.01598) (9.75,0.01314) (10,0.01074) (10.25,0.00873) (10.5,0.00705) (10.75,0.00565) (11,0.00450) (11.25,0.00356) (11.5,0.00279) (11.75,0.00217) (12,0.00168) (12.25,0.00128) (12.5,0.00097) (12.75,0.00073) (13,0.00054) (13.25,0.00040) (13.5,0.00029) (13.75,0.00020) (14,0.00014) (14.25,0.00010) (14.5,0.00007) (14.75,0.00005) (15,0.00003) (15.25,0.00002) (15.5,0.00001) (15.75,0.00001) (16,0.00000) (16.25,0.00000) (16.5,0.00000) (16.75,0.00000) (17,0.00000) (17.25,0.00000) (17.5,0.00000) (17.75,0.00000) (18,0.00000) (18.25,0.00000) (18.5,0.00000) (18.75,0.00000) (19,0.00000) (19.25,0.00000) (19.5,0.00000) (19.75,0.00000) (20,0.00000)};
\addplot[seriestwo, series] coordinates {(0,1.00000) (0.25,1.00000) (0.5,0.99993) (0.75,0.99965) (1,0.99897) (1.25,0.99764) (1.5,0.99540) (1.75,0.99201) (2,0.98720) (2.25,0.98078) (2.5,0.97254) (2.75,0.96233) (3,0.95003) (3.25,0.93558) (3.5,0.91893) (3.75,0.90010) (4,0.87913) (4.25,0.85609) (4.5,0.83111) (4.75,0.80431) (5,0.77588) (5.25,0.74598) (5.5,0.71483) (5.75,0.68263) (6,0.64961) (6.25,0.61600) (6.5,0.58201) (6.75,0.54789) (7,0.51383) (7.25,0.48005) (7.5,0.44674) (7.75,0.41410) (8,0.38228) (8.25,0.35144) (8.5,0.32171) (8.75,0.29321) (9,0.26604) (9.25,0.24027) (9.5,0.21596) (9.75,0.19315) (10,0.17188) (10.25,0.15214) (10.5,0.13393) (10.75,0.11722) (11,0.10199) (11.25,0.08819) (11.5,0.07577) (11.75,0.06465) (12,0.05476) (12.25,0.04604) (12.5,0.03840) (12.75,0.03175) (13,0.02602) (13.25,0.02112) (13.5,0.01697) (13.75,0.01349) (14,0.01059) (14.25,0.00821) (14.5,0.00628) (14.75,0.00473) (15,0.00351) (15.25,0.00255) (15.5,0.00182) (15.75,0.00127) (16,0.00086) (16.25,0.00057) (16.5,0.00037) (16.75,0.00023) (17,0.00013) (17.25,0.00008) (17.5,0.00004) (17.75,0.00002) (18,0.00001) (18.25,0.00000) (18.5,0.00000) (18.75,0.00000) (19,0.00000) (19.25,0.00000) (19.5,0.00000) (19.75,0.00000) (20,0.00000)};
\addplot[seriesthree, series] coordinates {(0,1.00000) (0.25,1.00000) (0.5,1.00000) (0.75,1.00000) (1,1.00000) (1.25,1.00000) (1.5,1.00000) (1.75,1.00000) (2,0.99999) (2.25,0.99998) (2.5,0.99996) (2.75,0.99992) (3,0.99987) (3.25,0.99977) (3.5,0.99963) (3.75,0.99943) (4,0.99914) (4.25,0.99873) (4.5,0.99818) (4.75,0.99745) (5,0.99649) (5.25,0.99527) (5.5,0.99372) (5.75,0.99179) (6,0.98941) (6.25,0.98651) (6.5,0.98303) (6.75,0.97888) (7,0.97398) (7.25,0.96825) (7.5,0.96160) (7.75,0.95396) (8,0.94524) (8.25,0.93535) (8.5,0.92423) (8.75,0.91181) (9,0.89801) (9.25,0.88278) (9.5,0.86607) (9.75,0.84786) (10,0.82812) (10.25,0.80685) (10.5,0.78404) (10.75,0.75973) (11,0.73396) (11.25,0.70679) (11.5,0.67829) (11.75,0.64856) (12,0.61772) (12.25,0.58590) (12.5,0.55326) (12.75,0.51995) (13,0.48617) (13.25,0.45211) (13.5,0.41799) (13.75,0.38400) (14,0.35039) (14.25,0.31737) (14.5,0.28517) (14.75,0.25402) (15,0.22412) (15.25,0.19569) (15.5,0.16889) (15.75,0.14391) (16,0.12087) (16.25,0.09990) (16.5,0.08107) (16.75,0.06442) (17,0.04997) (17.25,0.03767) (17.5,0.02746) (17.75,0.01922) (18,0.01280) (18.25,0.00799) (18.5,0.00460) (18.75,0.00236) (19,0.00103) (19.25,0.00035) (19.5,0.00007) (19.75,0.00000) (20,0.00000)};
\legend{$S(x)$, $a=1$, $a=3$, $a=6$}
\end{axis}
\end{tikzpicture}
\caption{Population survival function $S(x)$ (dashed) and survival function $\PP(\Omega>x)$ of individual limits, when an individual with limit $\omega$ has the survival function $(1-t/\omega)_+^a$, for several exponents $a$. Left: exponential population $S(x)=e^{-0.7x}$ (no population limit). Right: generalized Pareto population $S(x)=(1-x/20)_+^{10}$ (population endpoint $\tau=20$). The solid curves are ordered from left to right by increasing $a$. In both panels, the curve for $a=1$ is also the lower bound $S(x)+xf(x)$ for nonincreasing individual densities.}\label{fig:example}
\end{figure}

\section{Proofs}\label{sec:proofs}

The proofs of the three main theorems rest on a multiplicative factorization of the individual lifetime distribution. Let $B\sim\mathrm B(1,a)$, which has density $a(1-u)^{a-1}$ on $\oointerval01$ and survival function $\PP(B>u)=(1-u)_+^a$ for $u\ge0$. If $\Omega\in\oointerval0{+\infty}$ is independent of $B$, conditioning on $\Omega$ yields
\[
\PP(\Omega B>t)=\EE\big[\PP(B>t/\Omega\mid\Omega)\big]=\EE\Big[\Big(1-\frac t\Omega\Big)_+^a\Big],\qquad t\ge0.
\]
Thus $S$ admits a representation with exponent $a$ and limit $\Omega$ if and only if $T$ has the distribution of $\Omega B$ with $\Omega$ and $B\sim\mathrm B(1,a)$ independent. Passing to logarithms converts this product into the independent sum $\log T\stackrel{d}{=}\log\Omega+\log B$, so uniqueness of the distribution of $\Omega$ reduces to verifying that the Mellin transform $u\mapsto\EE[B^{\mathrm iu}]$ (the characteristic function of $\log B$) never vanishes on $\R$.

The explicit limit distributions in Theorem~\ref{thm:exact} follow from two classical beta--gamma product identities, which we verify directly for $b,c,d>0$. Let $G_1\sim\Gamma(b)$ and $G_2\sim\Gamma(c)$ be independent. The map $(g_1,g_2)\mapsto(y,u)\defeq(g_1+g_2,\,g_1/(g_1+g_2))$ from $\oointerval0{+\infty}^2$ onto $\oointerval0{+\infty}\times\oointerval01$ has inverse $(g_1,g_2)=(yu,\,y(1-u))$ with Jacobian determinant $-y$, so the joint density of $(Y,U)\defeq(G_1+G_2,\,G_1/(G_1+G_2))$ factors as
\[
\frac{(yu)^{b-1}e^{-yu}}{\Gamma(b)}\cdot\frac{(y(1-u))^{c-1}e^{-y(1-u)}}{\Gamma(c)}\cdot y
=\frac{y^{b+c-1}e^{-y}}{\Gamma(b+c)}\cdot\frac{\Gamma(b+c)}{\Gamma(b)\Gamma(c)}\,u^{b-1}(1-u)^{c-1}.
\]
Hence $Y\sim\Gamma(b+c)$ and $U\sim\mathrm B(b,c)$ are independent, and their product $YU=G_1$ has distribution $\Gamma(b)$ (the \emph{gamma--beta product identity}). Introducing a third independent variable $G_3\sim\Gamma(d)$, the ratio $U_1\defeq G_1/(G_1+G_2)\sim\mathrm B(b,c)$ is independent of $(G_1+G_2,G_3)$, and hence independent of $U_2\defeq(G_1+G_2)/(G_1+G_2+G_3)\sim\mathrm B(b+c,d)$. Since $G_2+G_3\sim\Gamma(c+d)$ is independent of $G_1$, the same result gives $U_1U_2=G_1/(G_1+G_2+G_3)\sim\mathrm B(b,c+d)$ (the \emph{beta--beta product identity}).

Theorem~\ref{thm:power} follows from a convexity criterion for representations with an exponent smaller than $1$ (Proposition~\ref{prop:mixture}). To prove the nonparametric lower bound in Theorem~\ref{thm:bound}, we disaggregate each $(k+1)$-monotone individual survival function via Lemma~\ref{lem:williamson} into a mixture of power-law curves with exponent $a=k$ and auxiliary limits $\omega$ bounded above by the true individual limit $\Omega$; aggregating over the population and re-applying Lemma~\ref{lem:williamson} to $S$ expresses the tail of $\omega$ directly in terms of derivatives of $S$. Figure~\ref{fig:scheme} summarizes the dependencies among these results.

\begin{figure}[htbp]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
  font=\fontsize{8.3}{10.1}\selectfont,
  execute at begin node={\hyphenpenalty=10000\exhyphenpenalty=10000\thinmuskip=3mu\medmuskip=4mu\thickmuskip=5mu},
  box/.style={draw=black!50, rounded corners=3pt, align=center, inner sep=3.5pt, minimum height=10mm, text width=40mm},
  analytic/.style={box, fill=green!12!white},
  certified/.style={box, draw=orange!70!black, fill=orange!13},
  literature/.style={box, fill=black!13},
  result/.style={box, draw=black, very thick, fill=green!7!white},
  open/.style={box, draw=red!55!black, dashed, fill=red!4},
  dependency/.style={-{Stealth[length=2mm]}, black!65, thick, rounded corners=3pt},
  heading/.style={font=\bfseries\fontsize{8.5}{10}\selectfont, text=black!65},
  panel/.style={draw=black!40, rounded corners=4pt, inner sep=6pt, fill=black!2}
]

\node[heading] at (0.0,1.00) {Common representation};
\node[heading] at (4.8,1.00) {Tools};
\node[heading] at (9.6,1.00) {Key steps};
\node[heading] at (14.4,1.00) {Results};
\node[analytic] (rep) at (0.00,-1.55) {\textbf{Product representation}\\
  $T\overset{d}{=}\Omega B$, with $B\sim\mathrm B(1,a)$\\ independent of $\Omega$\\
  Section~\ref*{sec:proofs}};
\node[analytic] (bg) at (4.80,0.00) {\textbf{Beta--gamma identities}\\
  Products of independent\\ beta and gamma variables\\
  Section~\ref*{sec:proofs}};
\node[literature] (will) at (4.80,-4.75) {\textbf{Inversion formula}\\
  Williamson; McNeil and\\ Ne\v{s}lehov\'a\\
  Lemma~\ref*{lem:williamson}};
\node[analytic] (expl) at (9.60,0.00) {\textbf{Explicit inversions}\\
  Exponential mixtures,\\ generalized Pareto\\
  Proof of Theorem~\ref*{thm:exact}};
\node[analytic] (mel) at (9.60,-3.10) {\textbf{Mellin transform}\\
  $\EE[B^{\mathrm iu}]\ne0$ for every real $u$\\
  Proof of Theorem~\ref*{thm:exact}(i)};
\node[analytic] (cond) at (9.60,-4.75) {\textbf{Conditional inversion}\\
  A limit $\omega\le\Omega$ for each person\\
  Proof of Theorem~\ref*{thm:bound}};
\node[result] (r1) at (14.40,0.00) {\textbf{Explicit distributions}\\
  Gamma and beta limits\\
  Theorem~\ref*{thm:exact}(ii)--(iv)};
\node[result] (r2) at (14.40,-1.55) {\textbf{No test for a limit}\\
  Same lifetimes, limits or not\\
  Corollary~\ref*{cor:test}};
\node[result] (r3) at (14.40,-3.10) {\textbf{Uniqueness and mean}\\
  $\EE[\Omega]=(a+1)\,\EE[T]$\\
  Theorem~\ref*{thm:exact}(i)};
\node[result] (r4) at (14.40,-4.75) {\textbf{Sharp lower bound}\\
  Attained for every $S$\\
  Theorem~\ref*{thm:bound}};
\node[analytic] (weyl) at (4.80,-6.60) {\textbf{Convexity criterion}\\
  $s^{1/a}$ convex, $a<1$\\
  Proposition~\ref*{prop:mixture}};
\node[analytic] (cond2) at (9.60,-6.60) {\textbf{Conditional inversion}\\
  $\omega\le\Omega$ for $a\le1$, tangent for $a\ge1$\\
  Proof of Theorem~\ref*{thm:power}};
\node[result] (r5) at (14.40,-6.60) {\textbf{Rapidly increasing mortality}\\
  Lower bound for every $a$\\
  Theorem~\ref*{thm:power}};
\begin{scope}[on background layer]
  \node[panel, fit=(r1)(r2)(r3)(r4)(r5)] {};
  \draw[dependency] (weyl) -- (cond2);
  \draw[dependency] (cond2) -- (r5);
  \draw[dependency] (r3.west) -- ++(-0.26,0) |- ([yshift=3mm]cond2.east);
  \draw[dependency] (rep.east) -- ++(0.4,0) |- (bg.west);
  \draw[dependency] (rep.east) -- ++(0.4,0) |- (mel.west);
  \draw[dependency] (bg) -- (expl);
  \draw[dependency] (expl) -- (r1);
  \draw[dependency] (r1) -- (r2);
  \draw[dependency] (mel) -- (r3);
  \draw[dependency] (r3) -- (r4);
  \draw[dependency] (will) -- (cond);
  \draw[dependency] (will.east) -- ++(0.28,0) |- ([yshift=3mm]cond2.west);
  \draw[dependency] (cond) -- (r4);
\end{scope}
\begin{scope}[shift={(-1.90,-7.00)}, every node/.style={font=\fontsize{8}{9.5}\selectfont, anchor=west}]
  \draw[draw=black, very thick, fill=green!7!white, rounded corners=1pt] (0,1.57) rectangle ++(0.28,0.24);
  \node at (0.4,1.69) {Result of the paper};
  \draw[draw=black!50, fill=green!12!white, rounded corners=1pt] (0,1.15) rectangle ++(0.28,0.24);
  \node at (0.4,1.27) {Analytical step};
  \draw[draw=black!50, fill=black!13, rounded corners=1pt] (0,0.73) rectangle ++(0.28,0.24);
  \node at (0.4,0.85) {Literature};
  \draw[dependency] (0,0.43) -- ++(0.56,0);
  \node at (0.65,0.43) {Used in the proof};
\end{scope}
\end{tikzpicture}
}
\caption{Structure of the proofs. Each arrow points from a statement to a step or a result whose proof uses it. The uniqueness in Proposition~\ref{prop:mixture} also uses Theorem~\ref{thm:exact}\,(i); this arrow is not drawn.}\label{fig:scheme}
\end{figure}
\FloatBarrier

\begin{proof}[Proof of Theorem~\ref{thm:exact}]
Let $B\sim\mathrm B(1,a)$. As established above, $S$ admits a representation with exponent $a$ and limit $\Omega\in\oointerval0{+\infty}$ if and only if $T\stackrel{d}{=}\Omega B$ with $\Omega$ independent of $B$.

(i) For every $u\in\R$, since $|g_1^{\mathrm iu}|=1$ on $\oointerval0{+\infty}$, the double integral
\[
\int_0^{+\infty}\int_0^{+\infty} g_1^{\mathrm iu}e^{-g_1}\,g_2^{a-1}e^{-g_2}\,dg_1\,dg_2
\]
converges absolutely and equals $\Gamma(1+\mathrm iu)\,\Gamma(a)$ by Fubini's theorem. Applying the change of variables $(g_1,g_2)=(yx,\,y(1-x))$ (Jacobian $y$) rewrites the same integral as
\[
\int_0^{+\infty} y^{a+\mathrm iu}e^{-y}\,dy\int_0^1 x^{\mathrm iu}(1-x)^{a-1}\,dx
=\Gamma(1+a+\mathrm iu)\,\frac{\EE[B^{\mathrm iu}]}{a}.
\]
Using $a\Gamma(a)=\Gamma(1+a)$, we obtain
\[
\Gamma(1+a+\mathrm iu)\,\EE[B^{\mathrm iu}]=\Gamma(1+\mathrm iu)\,\Gamma(1+a),\qquad u\in\R.
\]
Both factors on the left-hand side are finite, since $|\EE[B^{\mathrm iu}]|\le1$ and $|\Gamma(1+a+\mathrm iu)|\le\int_0^{+\infty} y^a e^{-y}\,dy=\Gamma(1+a)<+\infty$. On the right-hand side, $\Gamma(1+a)>0$ and $\Gamma(1+\mathrm iu)\ne0$ for all $u\in\R$: indeed, $\Gamma(1)=1$, and for $u\ne0$ combining $\Gamma(1+\mathrm iu)=\mathrm iu\,\Gamma(\mathrm iu)$ with Euler's reflection formula $\Gamma(z)\Gamma(1-z)=\pi/\sin(\pi z)$ at $z=\mathrm iu$ yields $|\Gamma(1+\mathrm iu)|^2=\pi u/\sinh(\pi u)>0$. Hence neither factor on the left-hand side vanishes, so
\[
\EE[B^{\mathrm iu}]=\frac{\Gamma(1+\mathrm iu)\,\Gamma(1+a)}{\Gamma(1+a+\mathrm iu)}\ne0,\qquad u\in\R.
\]
By independence, $\EE[T^{\mathrm iu}]=\EE[\Omega^{\mathrm iu}]\,\EE[B^{\mathrm iu}]$, so the ratio $\EE[\Omega^{\mathrm iu}]=\EE[T^{\mathrm iu}]/\EE[B^{\mathrm iu}]$ uniquely determines the characteristic function of $\log\Omega$ from $S$, and hence the distribution of $\Omega$. Finally, by Tonelli's theorem and independence, $\EE[T]=\EE[\Omega]\,\EE[B]$ in $\ocinterval0{+\infty}$, and $\EE[B]=a\int_0^1 x(1-x)^{a-1}\,dx=1/(a+1)$ gives $\EE[\Omega]=(a+1)\,\EE[T]$.

(ii) Since $S(t)=\EE[e^{-\Lambda t}]$, we have $T\stackrel{d}{=}E/\Lambda$, where $E\sim\Gamma(1)$ is independent of $\Lambda$. Let $Y\sim\Gamma(a+1)$ and $B\sim\mathrm B(1,a)$ be independent of each other and of $\Lambda$. By the gamma--beta product identity with $(b,c)=(1,a)$, $YB\sim\Gamma(1)\stackrel{d}{=}E$, so $(Y/\Lambda)B\stackrel{d}{=}T$ with $Y/\Lambda$ independent of $B$. Thus $Y/\Lambda$ yields a representation with exponent $a$, which is unique by~(i). When $\Lambda=\lambda>0$ is constant, $\Omega\stackrel{d}{=}Y/\lambda$ follows $\Gamma(a+1,\lambda)$. For any fixed $x>0$, the joint density of $\Omega$ on the survival event $\{T>x\}$ is
\[
\frac{\lambda^{a+1}\omega^ae^{-\lambda\omega}}{\Gamma(a+1)}\Big(1-\frac x\omega\Big)^a
=e^{-\lambda x}\,\frac{\lambda^{a+1}(\omega-x)^ae^{-\lambda(\omega-x)}}{\Gamma(a+1)},\qquad\omega>x.
\]
Dividing by $\PP(T>x)=e^{-\lambda x}$ shows that, conditionally on $\{T>x\}$, the remaining limit $\Omega-x$ has the same distribution $\Gamma(a+1,\lambda)$.

(iii) Here $T/\tau\sim\mathrm B(1,A)$. For $a=A$, taking $\Omega=\tau$ deterministically gives $\PP(\Omega B>t)=(1-t/\tau)_+^A=S(t)$ and $\EE[\Omega]=\tau=\frac{a+1}{A+1}\,\tau$. For $a<A$, let $W\sim\mathrm B(a+1,A-a)$ be independent of $B\sim\mathrm B(1,a)$. By the beta--beta product identity with $(b,c,d)=(1,a,A-a)$, we have $BW\sim\mathrm B(1,A)\stackrel{d}{=}T/\tau$, so $\Omega=\tau W$ gives a representation with exponent $a$, and its mean is $\EE[\Omega]=\tau\,\frac{a+1}{(a+1)+(A-a)}=\frac{a+1}{A+1}\,\tau$.

Suppose now that $a>A$ and, for contradiction, that $S(t)=\EE[(1-t/\Omega)_+^a]$ with $\Omega\in\oointerval0{+\infty}$. Since $S(\tau)=0$, we have $(1-\tau/\Omega)_+=0$ almost surely, that is, $\Omega\le\tau$ almost surely. For $t\in\oointerval0\tau$, it follows that
\[
S(t)\le\Big(1-\frac t\tau\Big)^a<\Big(1-\frac t\tau\Big)^A=S(t),
\]
a contradiction. No representation exists for $a>A$.

(iv) Let $a'\in\oointerval0a$, and let $B'\sim\mathrm B(1,a')$ and $Y'\sim\mathrm B(a'+1,a-a')$ be independent of each other and of $\Omega_a$. By the beta--beta product identity with $(b,c,d)=(1,a',a-a')$, $Y'B'\sim\mathrm B(1,a)\stackrel{d}{=}B$. Consequently, $(\Omega_aY')B'=\Omega_a(Y'B')\stackrel{d}{=}\Omega_aB\stackrel{d}{=}T$ with $\Omega_aY'$ independent of $B'$, so by~(i) the unique limit distribution at exponent $a'$ is that of $\Omega_aY'$. Because $Y'\in\oointerval01$ almost surely, we have $\Omega_aY'<\Omega_a$ almost surely, so $\PP(\Omega_{a'}>x)\le\PP(\Omega_a>x)$ for all $x>0$. Moreover,
\[
\PP(\Omega_a>x)-\PP(\Omega_{a'}>x)=\EE\big[\ind{\{\Omega_a>x\}}\,\PP(Y'\le x/\Omega_a\mid\Omega_a)\big].
\]
On the event $\{\Omega_a>x\}$ we have $x/\Omega_a\in\oointerval01$, and since $Y'$ has a strictly positive density on $\oointerval01$, $\PP(Y'\le x/\Omega_a\mid\Omega_a)>0$ on $\{\Omega_a>x\}$. Hence the inequality is strict whenever $\PP(\Omega_a>x)>0$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:test}]
By Theorem~\ref{thm:exact}\,(ii), the marginal survival function of a single lifetime equals $S$ in both populations. For $n$ independent individuals, the joint distribution of $(T_1,\dots,T_n)$ is the $n$-fold product of the distribution determined by $S$ in both populations, and therefore every (deterministic or randomized) test statistic based on the sample has the same distribution under both populations.
\end{proof}

\begin{lemma}[Williamson~\cite{Williamson1956}; McNeil and Ne\v{s}lehov\'a~\cite{McNeilNeslehova2009}]\label{lem:williamson}
Let $k\ge1$ be an integer, and let $s\colon\oointerval0{+\infty}\to\R$ satisfy $\lim_{t\downarrow0}s(t)=1$ and $\lim_{t\to+\infty}s(t)=0$. Then $s$ is $(k+1)$-monotone if and only if there exists a random variable $\omega\in\oointerval0{+\infty}$ such that $s(t)=\EE[(1-t/\omega)_+^k]$ for all $t>0$. In this case the distribution of $\omega$ is uniquely determined and satisfies
\begin{equation}\label{eq:inversion}
\PP(\omega>x)=\sum_{j=0}^k\frac{(-x)^j}{j!}\,s^{(j)}(x)\qquad\text{for all }x>0,
\end{equation}
where $s^{(k)}$ denotes the right-hand derivative of $s^{(k-1)}$.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:bound}]
Write $s_Z(t)\defeq\PP(T>t\mid Z)$ and $\Omega=\Omega(Z)=\inf\{t>0:s_Z(t)=0\}$. Because $T\in\oointerval0{+\infty}$ almost surely, for almost every realization of $Z$ we have $\lim_{t\downarrow0}s_Z(t)=1$ and $\lim_{t\to+\infty}s_Z(t)=0$ (whether $\Omega(Z)$ is finite or infinite), and by hypothesis $s_Z$ is $(k+1)$-monotone on $\oointerval0{+\infty}$. Applying Lemma~\ref{lem:williamson} conditionally to each such $s_Z$ yields a unique probability measure $\nu_Z$ on $\oointerval0{+\infty}$ such that
\[
s_Z(t)=\int_0^{+\infty}\Big(1-\frac tw\Big)_+^k\,\nu_Z(dw)\qquad\text{for all }t>0,
\]
with tail function given for every $x>0$ by
\begin{equation*}
\nu_Z(\oointerval x{+\infty})=\sum_{j=0}^k\frac{(-x)^j}{j!}\,s_Z^{(j)}(x).
\end{equation*}

We first verify that $Z\mapsto\nu_Z$ is a probability kernel. For every fixed $t>0$, the map $Z\mapsto s_Z(t)$ is measurable. Since $s_Z$ is $(k-1)$-times differentiable on $\oointerval0{+\infty}$ and has a finite right-hand $k$-th derivative everywhere, every derivative $s_Z^{(j)}(x)$ ($1\le j\le k$) is the pointwise limit of right-hand difference quotients $\big(s_Z^{(j-1)}(x+1/n)-s_Z^{(j-1)}(x)\big)/(1/n)$ as $n\to+\infty$. By induction on $j$, $Z\mapsto s_Z^{(j)}(x)$ is measurable for every $x>0$, and hence $Z\mapsto\nu_Z(\oointerval x{+\infty})$ is measurable for every $x>0$. Because the half-lines $\oointerval x{+\infty}$ ($x>0$) form a $\pi$-system generating the Borel $\sigma$-field on $\oointerval0{+\infty}$, $\nu_Z$ is a probability kernel.

Enlarging the probability space if necessary, let $\omega\in\oointerval0{+\infty}$ be a random variable with conditional distribution $\PP(\omega\in\cdot\mid Z)=\nu_Z$. We claim that $\omega\le\Omega$ almost surely. When $\Omega(Z)=+\infty$, this holds automatically because $\omega<+\infty$. When $\Omega(Z)<+\infty$, continuity of the convex function $s_Z$ implies $s_Z(\Omega(Z))=0$, so
\[
0=s_Z(\Omega(Z))=\int_0^{+\infty}\Big(1-\frac{\Omega(Z)}w\Big)_+^k\,\nu_Z(dw).
\]
Since the integrand is strictly positive for $w>\Omega(Z)$, it follows that $\nu_Z(\oointerval{\Omega(Z)}{+\infty})=0$. Thus $\PP(\omega\le\Omega\mid Z)=1$ almost surely, and taking expectations yields $\omega\le\Omega$ almost surely.

Taking expectations in $s_Z(t)=\EE[(1-t/\omega)_+^k\mid Z]$ gives the population representation
\[
S(t)=\EE[s_Z(t)]=\EE\Big[\Big(1-\frac t\omega\Big)_+^k\Big],\qquad t>0.
\]
By the sufficiency part of Lemma~\ref{lem:williamson}, $S$ is itself $(k+1)$-monotone and its inversion formula identifies the right-hand side of~\eqref{eq:bound} as $\PP(\omega>x)$ for every $x>0$. Since $\omega\le\Omega$ almost surely, we obtain
\[
\PP(\Omega>x)\ge\PP(\omega>x)=\sum_{j=0}^k\frac{(-x)^j}{j!}\,S^{(j)}(x)
\]
for every $x>0$, together with $\EE[\Omega]\ge\EE[\omega]=(k+1)\,\EE[T]$ by Theorem~\ref{thm:exact}\,(i).

Finally, to prove sharpness, let $S$ be any survival function arising from a population of $(k+1)$-monotone individuals, and let $\omega\in\oointerval0{+\infty}$ be the representing random variable constructed above. Consider the population in which each individual has limit $\tilde\Omega\defeq\omega$ and survival function $\tilde s(t)\defeq(1-t/\omega)_+^k$. Every $\tilde s$ is $(k+1)$-monotone (as noted after Definition~\ref{def:kmonotone}), the aggregate survival function is $\EE[\tilde s(t)]=\EE[(1-t/\omega)_+^k]=S(t)$, and $\PP(\tilde\Omega>x)=\PP(\omega>x)$ achieves equality in~\eqref{eq:bound} simultaneously for all $x>0$ as well as in $\EE[\tilde\Omega]=(k+1)\,\EE[T]$.
\end{proof}

\subsection*{Proof of Theorem~\ref{thm:power}}

\begin{lemma}\label{lem:minkowski}
Let $k\ge1$ be an integer, and let $s$ be a $(k+1)$-monotone survival function with $\lim_{t\downarrow0}s(t)=1$ and $\lim_{t\to+\infty}s(t)=0$. Then $s^{1/k}$ is convex on $\oointerval0{+\infty}$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:williamson}, $s(t)^{1/k}$ is the norm of the function $w\mapsto(1-t/w)_+$ in $L^k(\nu)$ for a probability measure $\nu$. The map $t\mapsto(1-t/w)_+$ is nonnegative and convex for every $w$. Minkowski's inequality gives the claim.
\end{proof}

The main step is the following criterion. For $a=1$, it is the case $k=1$ of Lemma~\ref{lem:williamson}.

\begin{proposition}[Convexity criterion]\label{prop:mixture}
Let $0<a<1$, and let $s$ be a nonincreasing function on $\oointerval0{+\infty}$ with $\lim_{t\downarrow0}s(t)=1$, $\lim_{t\to+\infty}s(t)=0$, and $s^{1/a}$ convex. Then there is a unique probability measure $\nu$ on $\oointerval0{+\infty}$ such that
\[
s(t)=\int_0^{+\infty}\Big(1-\frac tw\Big)_+^a\,\nu(dw)\qquad\text{for every }t>0 .
\]
\end{proposition}
\begin{proof}
Uniqueness follows from Theorem~\ref{thm:exact}\,(i). Let $h\defeq s^{1/a}$, which is convex, nonincreasing, and continuous on $\oointerval0{+\infty}$.

The idea is to reduce the exponent $a$ to the exponent $1$ by an integral transform, for which the representation is the classical one of convex functions. It remains to see that the transform $G$ of $s$ is convex. We write $G$ as a mixture of convex functions $V_r$.

\emph{Step 1: bounded support.} Suppose first that $h$ vanishes on $\cointerval{b}{+\infty}$ for some $b>0$. For $t>0$, let
\[
G(t)\defeq\int_t^{+\infty}(u-t)^{-a}s(u)\,du=\int_0^{+\infty}\Big(\frac{h(t+v)}v\Big)^a\,dv .
\]
We show that $G$ is convex. For $r>0$, the function $v\mapsto h(t+v)/v$ is nonincreasing on $\oointerval0{+\infty}$, strictly where it is positive, so it exceeds $r$ exactly on an interval $\oointerval0{V_r(t)}$ (empty if $h(t)=0$, with $V_r(t)=0$). The layer-cake formula gives
\[
G(t)=\int_0^{+\infty} a\,r^{a-1}\,V_r(t)\,dr .
\]
The number $u=t+V_r(t)$ is the solution of
\[
u-\frac{h(u)}r=t .
\]
The left-hand side is a continuous, strictly increasing, concave function of $u$. Its inverse is therefore convex in $t$, and so is $V_r(t)=u-t$. Hence $G$ is convex. It is also nonincreasing, and it vanishes on $\cointerval b{+\infty}$. Let $G''$ be the nonnegative measure given by its second derivative on $\oointerval0{+\infty}$. Then $G''(\oointerval b{+\infty})=0$ and $G(t)=\int_{\oointerval t{+\infty}}(w-t)\,G''(dw)$ for $t>0$.

Set $\rho\defeq\frac{\sin(\pi a)}{\pi a}\,G''$ and $\tilde s(t)\defeq\int_{\oointerval t{+\infty}}(w-t)^a\,\rho(dw)$. For $w>t$, the beta integral gives
\[
\int_t^w(u-t)^{-a}(w-u)^a\,du=(w-t)\,\Gamma(1-a)\,\Gamma(1+a)=\frac{\pi a}{\sin(\pi a)}\,(w-t).
\]
By Tonelli's theorem, $\int_t^{+\infty}(u-t)^{-a}\tilde s(u)\,du=G(t)$ for every $t>0$. The functions $s$ and $\tilde s$ thus have the same transform. We multiply this transform by $(t-x)^{a-1}$ and integrate over $t>x$. Since $\int_x^u(t-x)^{a-1}(u-t)^{-a}\,dt=\Gamma(a)\Gamma(1-a)$, we obtain $\int_x^{+\infty} s(u)\,du=\int_x^{+\infty}\tilde s(u)\,du<+\infty$ for every $x>0$. Both functions are nonincreasing and right-continuous, so $s=\tilde s$. Finally, let $\nu(dw)\defeq w^a\rho(dw)$. Then $s(t)=\int(1-t/w)_+^a\,\nu(dw)$, and monotone convergence as $t\downarrow0$ gives $\nu(\oointerval0{+\infty})=1$.

\emph{Step 2: general case.} If $h>0$ on $\oointerval0{+\infty}$, let $h_n\defeq(h-h(n))_+/(1-h(n))$ for integers $n$ with $h(n)<1$. Each $h_n$ is convex and nonincreasing, has the limit $1$ at $0^+$, and vanishes on $\cointerval n{+\infty}$. By Step~1, $s_n\defeq h_n^a$ is represented by a probability measure $\nu_n$, and $s_n\to s$ pointwise. For $t>0$,
\[
\nu_n(\ocinterval0t)\le1-s_n(t),\qquad\nu_n(\oointerval{2t}{+\infty})\le2^a\,s_n(t).
\]
The limits of the right-hand sides as $n\to+\infty$ are arbitrarily small for small $t$ and for large $t$, respectively. The sequence $(\nu_n)$ is therefore tight on $\oointerval0{+\infty}$, and a subsequence converges weakly to a probability measure $\nu$. The function $w\mapsto(1-t/w)_+^a$ is bounded and continuous, so $\nu$ represents $s$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:power}]
Let $s_Z$ denote the individual survival function and $h_Z\defeq s_Z^{1/a}$. As in the proof of Theorem~\ref{thm:bound}, $s_Z(0^+)=1$ and $s_Z(+\infty)=0$ almost surely.

(i) We may assume that $\Omega<+\infty$ almost surely. The function $h_Z$ is convex with $h_Z(0^+)=1$ and $h_Z(\Omega)=0$, so $h_Z(t)\le(1-t/\Omega)_+$. Hence $s_Z(t)\le(1-t/\Omega)_+^a$, and integration gives $\EE[T\mid Z]\le\Omega/(a+1)$.

(ii) By Proposition~\ref{prop:mixture} or, for $a=1$, Lemma~\ref{lem:williamson}, for almost every $Z$ there is a unique probability measure $\nu_Z$ on $\oointerval0{+\infty}$ with $s_Z(t)=\int(1-t/w)_+^a\,\nu_Z(dw)$. The map $\nu\mapsto(\int(1-t/w)_+^a\,\nu(dw))_{t\in\mathbb Q,\,t>0}$ is continuous for the weak convergence and injective on the Polish space of probability measures on $\oointerval0{+\infty}$. By the Lusin--Souslin theorem~\cite[Theorem~15.1]{Kechris1995}, its inverse is measurable on its image, so $\nu_Z$ is a probability kernel. Let $\omega$ have the conditional distribution $\nu_Z$ given $Z$. As in the proof of Theorem~\ref{thm:bound}, $s_Z(\Omega)=0$ implies $\omega\le\Omega$ almost surely. Taking expectations, we obtain $S(t)=\EE[(1-t/\omega)_+^a]$. Hence $\omega$ has the distribution of $\Omega_a$, by the uniqueness in Theorem~\ref{thm:exact}\,(i), and~\eqref{eq:power} follows.

Let $a<1$ and $\EE[T^{1-a}]<+\infty$. Since $T$ has the distribution of $\Omega_aB$ with $B\sim\mathrm B(1,a)$ independent of $\Omega_a$, $\EE[\Omega_a^{1-a}]<+\infty$. By Tonelli's theorem and the beta integral of the proof of Proposition~\ref{prop:mixture},
\[
G(t)=\frac{\pi a}{\sin(\pi a)}\,\EE\big[\Omega_a^{-a}(\Omega_a-t)_+\big]<+\infty .
\]
This function is convex, and its second derivative is the measure $\frac{\pi a}{\sin(\pi a)}\,w^{-a}\,\PP(\Omega_a\in dw)$, which gives~\eqref{eq:weyl}.

(iii) For $a\ge1$, $s_Z=h_Z^a$ is convex, so $S$ is convex. Let $f_Z(x)\ge0$ be minus the right-hand derivative of $s_Z$ at $x$. By monotone convergence of the difference quotients, $f(x)=\EE[f_Z(x)]$. Let $\Omega>x$, that is, $s_Z(x)>0$. The tangent to $h_Z$ at $x$, evaluated at $0$, gives
\[
1\ge h_Z(x)-x\,h_Z'(x)=h_Z(x)\Big(1+\frac{x\,f_Z(x)}{a\,s_Z(x)}\Big),
\]
where $h_Z'$ is the right-hand derivative. With $\phi(u)\defeq(1+xu/a)^a$, we obtain $\ind{\{\Omega>x\}}\ge s_Z(x)\,\phi\big(f_Z(x)/s_Z(x)\big)$, where the right-hand side is $0$ if $s_Z(x)=0$. The function $\phi$ is convex, and $f_Z(x)=0$ if $s_Z(x)=0$. Jensen's inequality for the probability measure with density $s_Z(x)/S(x)$ yields
\[
\PP(\Omega>x)\ge S(x)\,\EE\Big[\frac{s_Z(x)}{S(x)}\,\phi\Big(\frac{f_Z(x)}{s_Z(x)}\Big)\Big]\ge S(x)\,\phi\Big(\frac{f(x)}{S(x)}\Big),
\]
which is~\eqref{eq:tangent}.

\emph{Sharpness.} For~\eqref{eq:individual}, $s^{1/a}=(1-t/\Omega)_+$ is convex, and $\EE[\Omega_a]=(a+1)\EE[T]$ by Theorem~\ref{thm:exact}\,(i). This proves the claims on (i) and~(ii). For~\eqref{eq:tangent}, let $p\in\ocinterval01$ and $m>0$ be such that $q\defeq p(1+xm/a)^a\le1$. Let a proportion $q$ of the population have the limit $x+a/m$, let the others have the limit $x/2$, and let all the survival functions be given by~\eqref{eq:individual}. Then $S(x)=q\,(1-\frac x{x+a/m})^a=p$ and $\mu(x)=\frac a{(x+a/m)-x}=m$, and $\PP(\Omega>x)=q$. The case $\mu(x)=0$ does not occur when $S(x)>0$, because a convex function that is positive at $x$ and tends to $0$ at infinity has a negative right-hand derivative at $x$.
\end{proof}

\section*{Declarations}

\paragraph{Code and data availability.} No data were used. The manuscript source and the programs are available at \url{https://github.com/AdrienPortier/lifespan-limits}. In the folder \texttt{verification}, \texttt{check\_limits.py} checks the representations and the inversion formula by quadrature, and the bound~\eqref{eq:k1} for random mixtures. The program \texttt{gompertz.py} checks formula~\eqref{eq:weyl} for a Gompertz population. The values in Figures~\ref{fig:gompertz} and~\ref{fig:example} are computed by \texttt{make\_figure\_gompertz.py} and \texttt{make\_figure.py}. The proofs do not depend on these programs.

\paragraph{Funding.} This work received no external funding.

\paragraph{Use of AI tools.} This paper was written with extensive help from an AI assistant (Claude Opus 5.5), for the proofs, the programs, and the text. It has not been peer reviewed. The author is responsible for its content.


\begin{thebibliography}{99}\small\setlength{\itemsep}{2pt}

\bibitem{Barbi2018}
E.~Barbi, F.~Lagona, M.~Marsili, J.~W.~Vaupel, and K.~W.~Wachter,
\emph{The plateau of human mortality: demography of longevity pioneers},
Science \textbf{360} (2018), no.~6396, 1459--1461.

\bibitem{Belzile2022}
L.~R.~Belzile, A.~C.~Davison, J.~Gampe, H.~Rootz\'en, and D.~Zholud,
\emph{Is there a cap on longevity? A statistical review},
Annu. Rev. Stat. Appl. \textbf{9} (2022), no.~1, 21--45.

\bibitem{Einmahl2019}
J.~J.~Einmahl, J.~H.~J.~Einmahl, and L.~de~Haan,
\emph{Limits to human life span through extreme value theory},
J. Amer. Statist. Assoc. \textbf{114} (2019), no.~527, 1075--1080.

\bibitem{Hashorva2010}
E.~Hashorva,
\emph{On beta-product convolutions},
Scand. Actuar. J. \textbf{2013} (2013), no.~1, 69--83.

\bibitem{HuangMaller2021}
F.~Huang, R.~Maller, B.~Milholland, and X.~Ning,
\emph{A mixture model incorporating individual heterogeneity in human lifetimes},
Preprint, bioRxiv 2021.01.29.428902, 2021.

\bibitem{HuangMaller2022}
F.~Huang, R.~Maller, B.~Milholland, and X.~Ning,
\emph{A proposal for finite but unbounded human lifetimes},
Preprint, bioRxiv 2022.01.07.474862, 2022.

\bibitem{Kechris1995}
A.~S.~Kechris,
\emph{Classical Descriptive Set Theory},
Grad. Texts in Math. 156, Springer, New York, 1995.

\bibitem{LefevreLoisel2013}
C.~Lef\`evre and S.~Loisel,
\emph{On multiply monotone distributions, continuous or discrete, with applications},
J. Appl. Probab. \textbf{50} (2013), no.~3, 827--847.

\bibitem{McNeilNeslehova2009}
A.~J.~McNeil and J.~Ne\v{s}lehov\'a,
\emph{Multivariate Archimedean copulas, $d$-monotone functions and $\ell_1$-norm symmetric distributions},
Ann. Statist. \textbf{37} (2009), no.~5B, 3059--3097.

\bibitem{MissovVaupel2015}
T.~I.~Missov and J.~W.~Vaupel,
\emph{Mortality implications of mortality plateaus},
SIAM Rev. \textbf{57} (2015), no.~1, 61--70.

\bibitem{PakesNavarro2007}
A.~G.~Pakes and J.~Navarro,
\emph{Distributional characterizations through scaling relations},
Aust. N. Z. J. Stat. \textbf{49} (2007), no.~2, 115--135.

\bibitem{RobbenKleinow2026}
J.~Robben and T.~Kleinow,
\emph{Socio-demographic inequalities in the maximum human lifespan: evidence from Belgium and the Netherlands},
Preprint, arXiv:2604.07974, 2026.

\bibitem{RootzenZholud2017}
H.~Rootz\'en and D.~Zholud,
\emph{Human life is unlimited---but short},
Extremes \textbf{20} (2017), no.~4, 713--728.

\bibitem{Vaupel1979}
J.~W.~Vaupel, K.~G.~Manton, and E.~Stallard,
\emph{The impact of heterogeneity in individual frailty on the dynamics of mortality},
Demography \textbf{16} (1979), no.~3, 439--454.

\bibitem{Williamson1956}
R.~E.~Williamson,
\emph{Multiply monotone functions and their Laplace transforms},
Duke Math. J. \textbf{23} (1956), no.~2, 189--207.

\end{thebibliography}
\end{document}